\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newtheorem{fact}[theorem]{Input}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}
\newcommand{\tri}{\Delta}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\rsgn}{\operatorname{rsgn}}
\newcommand{\ad}{\operatorname{ad}}
\numberwithin{equation}{section}

\title[Partial finite type invariants]{Partial finite type invariants of four spheres}
\author{Zhenghan Wang}
\email{zhenghwa@math.ucsb.edu}
\address{Department of Mathematics, University of California, Santa Barbara, CA 93106, USA}

\begin{document}

\begin{abstract}
In an earlier paper we proposed a theory of finite type invariants of homotopy $4$-spheres, parallel to Ohtsuki's theory for homology $3$-spheres.  In the theory, surgery on links is replaced by surgery on links of tori, and no non-trivial invariant is known to be of finite type for all links of tori. Here we study \emph{partial} finite type invariants, which satisfy the finite type condition along given tori, with rational, $\ell$-adic and mod $\ell$ coefficients. We provide evidence for two partial finite type invariants---both from the counts of non-abelian monopoles. The first is the invariant $\delta$ that comes from the work of Alp\"oge and Claude. Given their results, and with a finite computation, we prove the conjecture in the earlier paper: on the sequence $\Sigma_b$, $b\in\Z$, of surgeries on their torus in $S^4$, $\delta(\Sigma_b)=2|m(b)|$ with a polynomial $m$ of degree at most $4$. So $\delta^2$ is of finite type of degree at most $8$ on this sequence and not constant, and infinitely many of the $\Sigma_b$ are pairwise not diffeomorphic. The polynomial is determined up to two integers, which we conjecture to be zero. The second is the monopole degree $\nu$ of OpenAI, taken modulo $3$. Given their results, $\nu^2$ modulo $3$ is equal to $1$ on all refillings of their exotic sphere $E$. We solve the local problem for slow solutions on the neck $T^3\times[0,\infty)$ at the points of order two completely. Under the assumption of a gluing theorem along $T^3$, and of the cutting theorem of OpenAI for a family of homotopy $4$-spheres $E_j$ with $E_0=S^4$ and $E_1=E$, we show that $\nu^2$ modulo $3$ is a nonconstant partial finite type invariant on this family, with period $9$ in $j$. The prime $3$ appears because the moduli spaces have ends only at points of order three.
\end{abstract}
\maketitle
\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}\label{sec:intro}

In \cite{Wa} a theory of finite type invariants of homotopy $4$-spheres is proposed. It is modeled on Ohtsuki's theory for integral homology $3$-spheres \cite{O}. Algebraically split links are replaced by links of tori, and the condition ``algebraically split'' by the condition that the surgery directions are null-homotopic in the complement. The theory was inspired by the recent constructions of exotic $4$-spheres by OpenAI \cite{X,E,D} and by Alp\"oge and Claude \cite{AC}, which are all obtained by surgery on a single torus in $S^4$ \cite[Sec.~2.3.5]{Wa}.

The main open problem of the theory is to find non-trivial examples. We do not settle it here, instead study a weaker version. An invariant may satisfy the finite type condition for all links that consist of parallel copies of a given torus, or of a given link of tori. We then call such an invariant a \emph{partial finite type invariant} (Definition~\ref{def:partial}). Over $\Q$ this means that the invariant is a polynomial in the surgery coefficients. Over $\F_\ell$ it means that the invariant is periodic with a power of $\ell$ as period, and over the $\ell$-adic integers it means that it is a continuous function of the surgery coefficients. These variations matter for our examples: our first one is a polynomial, and our second one is naturally defined only modulo $3$.

\subsection{The first example: \texorpdfstring{$\delta$}{delta}}
Let $F\subset S^4$ be the torus of \cite{AC} and $\Sigma_b$, $b\in\Z$, the sequence of surgeries on $F$, so that $\Sigma_0=S^4$ and $\Sigma_1$ is the exotic sphere of \cite{AC}. In \cite{Wa} we showed that the count of monopoles in \cite{AC} defines an invariant $\delta$ of oriented homotopy $4$-spheres, and we conjectured that $\delta^2$ is of finite type on this sequence. Put $\tri_b=b(2b-1)$.

\begin{maintheorem}[given \cite{AC}, computed]\label{thm:A}
The number $\delta(\Sigma_b)$ is defined for all $b\in\Z$, and there are integers $\xi,\eta$ such that
\[
\delta(\Sigma_b)=2|m_b|,\qquad m_b=(1+2\xi)\,\tri_b+(3+5\xi+\eta)\,\frac{\tri_b(\tri_b-1)}3\qquad(b\in\Z).
\]
So $\delta^2$ is a nonconstant partial finite type invariant on $\{\Sigma_b\}$, of degree at most $8$ over $\Q$. The sphere $\Sigma_b$ is exotic for all $b\ne0$ with at most one exception, which is even, and infinitely many of the $\Sigma_b$ are pairwise not diffeomorphic.
\end{maintheorem}
This is Conjecture 3.9(a) of \cite{Wa}. Part (b) of the conjecture, $\delta(\Sigma_b)=2\tri_b^2$, is the statement $\xi=\eta=0$. We reduce it to the absence of solutions at six explicit points (Proposition~\ref{prop:criterion}), and we give numerical evidence, but we do not prove it. The reason for the polynomial is elementary: the surgery coefficient enters only through the mesh of a lattice, and the number of lattice points in a polytope is a polynomial.

\subsection{The second example: \texorpdfstring{$\nu$}{nu} modulo 3}
The monopole degree $\nu$ of \cite{D} takes the value $\pm1$ modulo $3$ on the sphere $E$ of \cite{E}. By \cite[Thm.~2.19]{Wa} $E$ is obtained from $S^4$ by one surgery on a torus $T_0$. Let $E_j$, $j\in\Z$, be the sequence of surgeries on $T_0$, so that $E_0=S^4$ and $E_1=E$. Given \cite{E}, all $E_j$ are homotopy $4$-spheres (Theorem~\ref{thm:allslopes}).

\begin{maintheorem}[given \cite{D,E}]\label{thm:B}
For all refillings $E(\ell)$ of the four caps of $E$, $\ell\in\Z^8$, we have $\nu(E(\ell))^2\equiv1$ modulo $3$. So all $E(\ell)$ are exotic.
\end{maintheorem}

\begin{maintheorem}[given \cite{D,E}]\label{thm:C}
Assume gluing along $T^3$ {\normalfont(Hypothesis~\ref{hyp:glue})} and the cutting theorem of \cite{E} for the $E_j$ {\normalfont(Hypothesis~\ref{hyp:cut})}. Then $j\mapsto\nu(E_j)^2$ modulo $3$ has period $9$. It is $0$ for $j\equiv0$ and $1$ for $j\equiv\pm1$ modulo $9$. So $\nu^2$ modulo $3$ is a nonconstant partial finite type invariant on $\{E_j\}$, of degree at most $8$, and $E_j$ is exotic for all $j\equiv\pm1$ modulo $9$.
\end{maintheorem}

The assumption about $T^3$ is natural, because a torus surgery changes a neighbourhood whose boundary is $T^3$. For the Seiberg--Witten equations the corresponding theorem is due to Morgan, Mrowka and Szab\'o \cite{MMS}. For the group of rank two that appears here it is open. What we prove without any assumption is the local statement that decides the prime: at the points of order two of the torus of flat connections, slow solutions have codimension at least three, so the moduli spaces have no corners there (Theorem~\ref{thm:ordertwo}). Corners occur only at points of order three, and this is why $\nu$ should be of finite type modulo $3$ and not modulo another prime. Under the gluing assumption we also get a normal form for the count as a function of the slope (Theorem~\ref{thm:normal}).

\subsection{What is proved and what is not}
The status of the subject requires some care, and we separate four kinds of statements.
\begin{itemize}
\item A theorem, proposition or lemma without a condition is proved here or in \cite{Wa}, with standard results.
\item A statement marked ``given'' uses results of the manuscripts \cite{AC}, \cite{D}, \cite{E}. We take them as given and have not verified them. Those that we use are listed as Inputs, or cited at the place where they are used.
\item A statement that begins with ``Assume'' uses a Hypothesis, which nobody has proved.
\item A statement marked ``computed'' depends on a finite computer calculation, described in Section~\ref{sec:computed}.
\end{itemize}
Section~\ref{sec:rests} lists what each result rests on. We do not claim that $\delta^2$ or $\nu^2$ is of finite type for all links of tori, and this paper is not an independent proof that exotic $4$-spheres exist.

\subsection{Organisation}
The paper has four sections. The rest of this introduction recalls the definition of finite type invariants and treats the variations with $\ell$-adic and finite coefficients (Section~\ref{sec:theory}). Section~\ref{sec:delta} is about $\delta$: the definition, the results on the sequence $\Sigma_b$, and the proofs. Section~\ref{sec:nu} is about $\nu$ modulo $3$: the spheres $E_j$ and the known values, a reduction to dimension three, the local problem on $T^3\times[0,\infty)$, and the consequences of gluing. Section~\ref{sec:final} compares the two examples with each other and with known theories, lists open problems, and says what each result rests on and what was computed.

Numbers such as ``Lemma 22.3'' without a link refer to \cite{AC}. The manuscripts \cite{D,E} are cited by the names of their statements.

\subsection{Finite type invariants and their variations}\label{sec:theory}

\subsubsection{The definition}
We recall the theory of \cite{Wa}, where the proofs that are not given here can be found.

Let $\cS$ be the set of oriented smooth homotopy $4$-spheres up to orientation preserving diffeomorphism. A \emph{link of tori} $T=T_1\sqcup\dots\sqcup T_n$ in $\Sigma\in\cS$ consists of disjoint embedded oriented tori. We write $N(T_i)$ for a tubular neighbourhood, $W=\Sigma\setminus N(T)$ for the exterior, and $\mu_i$ for the meridian of $T_i$. Since $H_2(\Sigma)=0$, the normal bundles are trivial, and there is a canonical framing for which the push-offs of curves on $T_i$ are null-homologous in $\Sigma\setminus T_i$. A \emph{direction} on $T_i$ is a primitive class $\alpha_i\in H_1(T_i;\Z)$, and $\alpha_i'$ is its push-off to $\partial N(T_i)$. \emph{Surgery on $T_i$ of multiplicity $q\in\Z$} removes $N(T_i)\cong T^2\times D^2$ and glues it back such that $\mu_i+q\,\alpha_i'$ bounds the disk. For $I\subseteq\{1,\dots,n\}$ and $q\in\Z^n$ let $\Sigma_{I,q}$ be the result of the surgeries of multiplicity $q_i$ on $T_i$ for $i\in I$. We write $\Sigma_I$ if all $q_i=1$, and $\Sigma_q$ if $I=\{1,\dots,n\}$.

\begin{definition}[{\cite[Def.~2.1]{Wa}}]\label{def:null}
The pair $(T,\alpha)$ is \emph{$\pi_1$-null} if every $\alpha_i'$ is null-homotopic in the exterior $W$.
\end{definition}

\begin{definition}[{\cite[Def.~2.2]{Wa}}]\label{def:ft}
For a $\pi_1$-null link $(T,\alpha)$ put
\[
[\Sigma;T,\alpha]=\sum_{I}(-1)^{|I|}\,\Sigma_I\ \in\Z[\cS].
\]
Let $R$ be a commutative ring, and let $\cF_n\subseteq R[\cS]$ be spanned by these elements for all $\pi_1$-null links with $n$ components. An invariant $v:\cS\to R$ is \emph{of finite type of degree $\le d$} if its linear extension vanishes on $\cF_{d+1}$.
\end{definition}

The definition makes sense because surgery on a $\pi_1$-null link never leaves the class of homotopy $4$-spheres: the group $\pi_1(\Sigma_{I,q})$ is $\pi_1(W)$ modulo the elements $\mu_i(\alpha_i')^{q_i}$, $i\in I$, and $\mu_j$, $j\notin I$. Since $\alpha_i'=1$ in $\pi_1(W)$ this is $\pi_1(\Sigma)=1$, and the Euler characteristic stays $2$.

We use three properties from \cite[Lemmas 2.4--2.6]{Wa}. Sublinks of $\pi_1$-null links are $\pi_1$-null, and so are the links obtained by surgery on some components (with the new core tori) and by adding parallel copies of components. The filtration is decreasing, $\cF_m\cdot\cF_n\subseteq\cF_{m+n}$ under connected sum, and the product of invariants of degrees $\le d$ and $\le e$ has degree $\le d+e$. And surgeries of multiplicities $q_1,\dots,q_k$ on $k$ parallel copies of one torus have the same effect as one surgery of multiplicity $q_1+\dots+q_k$.

\subsubsection{Partial finite type invariants}
For the torus of our second example we do not know whether the direction is null-homotopic in the complement. What we know is that all surgeries give homotopy $4$-spheres. This is enough for what follows.

\begin{definition}\label{def:adm}
A link of tori with directions $(T,\alpha)$ in $\Sigma\in\cS$ is \emph{admissible} if all $\Sigma_{I,q}$, $I\subseteq\{1,\dots,n\}$, $q\in\Z^n$, are homotopy $4$-spheres. We call the map $\Z^n\to\cS$, $q\mapsto\Sigma_q$, the \emph{family} of $(T,\alpha)$, and for $n=1$ its \emph{sequence}.
\end{definition}

Every $\pi_1$-null link is admissible. If $(T,\alpha)$ is admissible, so is every link $T'$ that consists of parallel copies of its components, in every $\Sigma_q$, since surgery on $T'$ gives members of the same family.

\begin{definition}\label{def:partial}
Let $(T,\alpha)$ be admissible, and let $f$ be an invariant with values in a ring or an abelian group $R$ that is defined on a subset of $\cS$ containing the family of $(T,\alpha)$. We say that $f$ is \emph{of finite type of degree $\le d$ along $(T,\alpha)$}, or \emph{on the family}, if
\[
\sum_I(-1)^{|I|}f\bigl((\Sigma_q)_I\bigr)=0
\]
for all $q\in\Z^n$ and all links $T'\subset\Sigma_q$ of $d+1$ parallel copies of components of $T$. A \emph{partial finite type invariant} is an invariant that is defined on a part of $\cS$ and is of finite type along a given admissible link, or along each link of a given class.
\end{definition}

\begin{proposition}\label{prop:lines}
The invariant $f$ is of finite type of degree $\le d$ along $(T,\alpha)$ if and only if the function $q\mapsto f(\Sigma_q)$ on $\Z^n$ is killed by all differences of order $d+1$. If $R=\Q$, this means that it is a polynomial of degree $\le d$. A finite type invariant of degree $\le d$ in the sense of Definition~\ref{def:ft} is of finite type of degree $\le d$ along every $\pi_1$-null link.
\end{proposition}
\begin{proof}
Let $T'$ contain $k_i$ parallel copies of $T_i$, $\sum k_i=d+1$. Surgery on a subset of them changes $q_i$ by the number of chosen copies of $T_i$. So the alternating sum is $\prod_i(1-\tau_i)^{k_i}$ applied to $q\mapsto f(\Sigma_q)$, where $\tau_i$ is the shift of $q_i$ by one. The products of $d+1$ factors $1-\tau_i$ generate all differences of order $d+1$ in unit directions, and hence in all directions, since $1-\tau^{a}$, $a\in\Z^n$, lies in the ideal generated by the $1-\tau_i$. The last statement holds since $T'$ is $\pi_1$-null.
\end{proof}

So the partial condition is necessary for finite type. It is a real restriction on an invariant: the values on a sequence are then determined by any $d+1$ consecutive ones.

\subsubsection{The variations with finite and \texorpdfstring{$\ell$}{l}-adic coefficients}\label{sec:adic}
Let $\ell$ be a prime.

\begin{proposition}\label{prop:period}
Let $f:\Z^n\to\Z/\ell^k$. Some order of differences kills $f$ if and only if $f$ is periodic in each variable with a power of $\ell$ as period. If $k=n=1$, $f$ has period $\ell^s$ if and only if it is killed by the differences of order $\ell^s$, that is, has degree $\le\ell^s-1$.
\end{proposition}
\begin{proof}
If $f$ is killed by all differences of order $d+1$, it is a combination of products $\prod_i\binom{q_i}{a_i}$ with $\sum a_i\le d$, and each $\binom{q}{a}$ is periodic modulo $\ell^k$ with a power of $\ell$ as period. Conversely, let $f$ have period $\ell^s$ in each variable. In $\Z[\tau_i]$ we have $(\tau_i-1)^{\ell^s}=(\tau_i^{\ell^s}-1)+\ell\,g(\tau_i)$, so $(\tau_i-1)^{k\ell^s}$ acts on $f$ as $\ell^kg(\tau_i)^k=0$. A product of $n(k\ell^s-1)+1$ factors $\tau_i-1$ contains such a power for some $i$. For $k=n=1$ use $(\tau-1)^{\ell^s}=\tau^{\ell^s}-1$ over $\F_\ell$.
\end{proof}

So there are more invariants of finite type over $\F_\ell$ than reductions of rational ones. On the other hand, a nonconstant function of $q$ modulo $2$ is of finite type over $\F_2$, but over no other $\F_\ell$. More generally, a function from a finitely generated group $\Gamma$ to $\F_\ell$ vanishes on a power of the augmentation ideal if and only if it factors through a finite $\ell$-group quotient of $\Gamma$. Indeed, the augmentation ideal of a finite $\ell$-group over $\F_\ell$ is nilpotent, and the elements $g$ with $g-1$ in the $d$-th power of the augmentation ideal form a normal subgroup whose quotient is a finite $\ell$-group.

\begin{definition}\label{def:adic}
An invariant $f$ with values in the $\ell$-adic integers $\Z_\ell$ is \emph{$\ell$-adically of finite type} along $(T,\alpha)$ if for every $k$ its reduction modulo $\ell^k$ is of finite type along $(T,\alpha)$, with a degree that may depend on $k$.
\end{definition}

\begin{proposition}\label{prop:mahler}
For a function $f:\Z\to\Z_\ell$ the following are equivalent:
\begin{enumerate}[label=(\alph*)]
\item for every $k$ some order of differences kills $f$ modulo $\ell^k$;
\item $f$ is uniformly continuous for the $\ell$-adic topology on $\Z$, so it extends to a continuous function $\Z_\ell\to\Z_\ell$;
\item $f(q)=\sum_{n\ge0}a_n\binom qn$ with $a_n\in\Z_\ell$ and $a_n\to0$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:period}, (a) says that for every $k$ there is an $s$ such that $q\equiv q'$ modulo $\ell^s$ implies $f(q)\equiv f(q')$ modulo $\ell^k$. This is (b). The equivalence of (b) and (c) is Mahler's theorem \cite{Mah}.
\end{proof}

A rational finite type invariant with integral values on a sequence is $\ell$-adically of finite type for \emph{every} $\ell$, with a degree that does not depend on $\ell$ and $k$. An invariant that is of finite type for one prime only is a different kind of object. Our two examples are of these two kinds.

\subsubsection{What a partial invariant detects}
\begin{proposition}\label{prop:detect}
Let $\Sigma_q$, $q\in\Z$, be the sequence of an admissible torus with $\Sigma_0=S^4$, and let $f$ be of finite type of degree $\le d$ on it, with $f(\Sigma_1)\ne f(S^4)$.
\begin{enumerate}[label=(\alph*)]
\item If $f$ has rational values, then $\Sigma_q$ is exotic for all $q$ with at most $d$ exceptions, one of them $q=0$, each $\Sigma_q$ is orientedly diffeomorphic to at most $d$ of the $\Sigma_{q'}$, and infinitely many of the $\Sigma_q$ are pairwise not diffeomorphic.
\item If $f$ has values in $\Z/\ell^k$, there is an $s$ such that $\Sigma_q$ is exotic for all $q\equiv1$ modulo $\ell^s$. For values in $\F_\ell$ every $s$ with $\ell^s>d$ will do.
\end{enumerate}
\end{proposition}
\begin{proof}
Since $S^4$ has an orientation reversing diffeomorphism, $f(\Sigma_q)\neq f(S^4)$ implies that $\Sigma_q$ is exotic. In (a) the function $q\mapsto f(\Sigma_q)$ is a nonconstant polynomial of degree $\le d$, so it takes each value at most $d$ times. An unoriented diffeomorphism class contains at most two oriented ones. (b) is Proposition~\ref{prop:period}.
\end{proof}

So modulo $\ell$ one value detects infinitely many exotic members of a sequence, but it does not show that they are different from each other.

\section{The invariant \texorpdfstring{$\delta$}{delta}}\label{sec:delta}

This section is about the first example. We recall the definition of $\delta$ and state the results on the sequence $\Sigma_b$ (Sections~\ref{sec:defdelta} and~\ref{sec:deltaresults}). The remaining subsections contain the proofs.

\subsection{The definition and the sequence}\label{sec:defdelta}

\subsubsection{What is counted}
We recall the definition of $\delta$ from the monopole equations with the gauge group is $G=SU(2)_1\times SU(2)_2\times U(1)_0\times U(1)'$ ~\cite{Wa} \cite[Sec.~4]{AC}. 

Let $E_1,E_2,L_0,L'$ be the corresponding bundles. The unknowns are a connection and two kinds of spinors. The spinor $R=(R_1,R_2)$ has values in $E_1\otimes\ad E_2\otimes L_0$. The spinor $x$ is a doublet of one of the two $SU(2)$ factors, twisted by $L'$. If it is a doublet of $SU(2)_1$ we get the system $U_1$, and if it is a doublet of $SU(2)_2$ the system $U_2$. The finite group $\Gamma=\{(\epsilon,\epsilon_2;\epsilon,\epsilon)\}\subset G$, $\epsilon,\epsilon_2=\pm1$, acts trivially on all fields of $U_1$. For suitable metrics the solutions of $U_1$ form a compact set modulo gauge, and there is a degree, the signed number of solutions after a small perturbation.

The equations are written on a \emph{bundle datum}, with transition functions over a finite atlas. We use \emph{diagonal} data, for which both $SU(2)$ bundles are identified with the spinor bundle $S^+$ and the line bundles are trivial. The \emph{levels} are the second Chern numbers of the two $SU(2)$ bundles, up to sign, and a \emph{sibling} is a datum that is isomorphic to the given one off a finite set. Siblings appear when solutions bubble.

If the metric varies in a path, solutions can disappear into configurations with $x\equiv0$. In \cite{AC} this is controlled by a \emph{sandwich} \cite[Def.~6.1]{AC}: a diagonal datum with a path of metrics and couplings, $s\in[0,1]$, such that
\begin{enumerate}[label=(S\arabic*)]
\item no solution of $U_1$ has $x\equiv0$ along the path;
\item $U_2$ has no solution at $s=0$;
\item $U_1$ has no solution of higher level at $s=1$.
\end{enumerate}
In (S1) and (S2) the solutions on all siblings are included whose levels are at least those of the datum. A degree of the sandwich is a degree of $U_1$ at $s=1$. If there is one, it is unique up to sign.

\begin{definition}[{\cite[Thm.~3.4]{Wa}}]\label{def:delta}
Let $X$ be an oriented homotopy $4$-sphere that has a sandwich with a degree. Then $\delta(X)$ is the absolute value of the degree of any sandwich on $X$ that induces the given orientation.
\end{definition}

\begin{fact}[{\cite[Thm.~B, Thm.~C, Prop.~25.4]{AC}}]\label{in:AC}
Every degree of every sandwich on $S^4$ is $0$, and the constant path at the round metric is a sandwich on $S^4$ with degree $0$. On $\Sigma_1$ there is a sandwich whose degree is twice an odd number.
\end{fact}

\begin{theorem}[{\cite[Thm.~3.4, 3.7, Cor.~3.8]{Wa}, given \cite[Thm.~12.1, Sec.~4--6, 13]{AC}}]\label{thm:unique}
The number $\delta(X)$ does not depend on the sandwich. So $\delta$ is an invariant of oriented diffeomorphism, defined for all $X$ that have a sandwich with a degree. It takes values in $\{0,2,4,\dots\}$, $\delta(S^4)=0$ and $\delta(\Sigma_1)\equiv2$ modulo $4$.
\end{theorem}
The idea of the first statement is to run one sandwich backwards, to join its beginning to the beginning of the other one by any path of metrics, and to run the other one forwards. Along this path the joint system of \cite[Sec.~13]{AC}, with both spinors, loses no solutions, by (S1)--(S3). The degree is even because of a symmetry $C$, which acts by $R_2\mapsto-R_2$ and inverts $U(1)_0$: the part of the linearised equations that is fixed by $C$ has index $-10$, so after a small symmetric perturbation the solutions come in pairs $\{c,Cc\}$ with equal signs. Both proofs are given in full in \cite{Wa}.

\subsubsection{The sequence}
The torus $F\subset S^4$ of \cite{AC} has a complement with group $\pi_1(S^4\setminus F)=\Z$, generated by the meridian $z$. Let $\lambda_0$ be the null-homologous push-off of a certain curve on $F$ (it is called $\delta_0$ in \cite{AC}). It is null-homotopic, since the group is $\Z$. So $F$ is $\pi_1$-null in this direction, and its sequence is
\[
\Sigma_b=\text{surgery on $F$ with new meridian }z+b\,\lambda_0,\qquad b\in\Z,
\]
with $\Sigma_0=S^4$ \cite[Thm.~G.1]{AC} and $\Sigma_1$ the exotic sphere of \cite{AC}. The $\Sigma_b$ are oriented by the complement of $F$, which they share. Put
\[
p=|1-4b|,\qquad \tri_b=\frac{p^2-1}8=b(2b-1),\qquad C_4=\binom{2b+1}4=\frac{\tri_b(\tri_b-1)}6 .
\]
The odd number $p$ is the number of \emph{prongs} of the core, see Section~\ref{sec:model}. The number $\tri_b$ is the triangular number $1+2+\dots+\frac{p-1}2$. For $b=0,1,-1,2,-2,3$ it is $0,1,3,6,10,15$.

\subsection{The results on \texorpdfstring{$\delta$}{delta}}\label{sec:deltaresults}

\begin{theorem}[given \cite{AC}, computed]\label{thm:main}
\begin{enumerate}[label=(\alph*)]
\item $\delta(\Sigma_b)$ is defined for all $b\in\Z$, and there are integers $\xi,\eta$ such that
\begin{equation}\label{eq:main}
\delta(\Sigma_b)=2|m_b|,\qquad m_b=(1+2\xi)\,\tri_b+2(3+5\xi+\eta)\,C_4\qquad(b\in\Z).
\end{equation}
In particular $\frac12\delta(\Sigma_b)\equiv b$ modulo $2$.
\item On the sequence $\{\Sigma_b\}$ the invariant $\delta^2$ is not constant and of finite type of degree at most $8$ over $\Q$. Its reductions modulo $\ell^k$ are of finite type of degree at most $8$, for all primes $\ell$ and all $k$.
\item On the sequence $\{\Sigma_b\}$ the invariant $\frac12\delta$ modulo $2$ is of finite type of degree one over $\F_2$.
\end{enumerate}
\end{theorem}
Part (a) is proved in Sections~\ref{sec:metrics} to~\ref{sec:chambers}. Since $2C_4=\frac13\tri_b(\tri_b-1)$, it is the formula of Theorem~\ref{thm:A}. The square in (b) is needed because $\delta$ is an absolute value. The signs of the $m_b$ are chosen by us for each $b$, and we have not shown that the count has a natural sign.

\begin{proof}[Proof of (b) and (c)]
By (a), $\delta(\Sigma_b)^2=4m_b^2$, and $m_b$ is the value at $b$ of a polynomial of degree at most $4$. So $\delta^2$ is killed by all differences of order $9$. This also holds modulo $\ell^k$. It is not constant, since $\delta(\Sigma_0)=0$ and $\delta(\Sigma_1)=2|1+2\xi|\ne0$. Modulo $2$ the function $\frac12\delta$ is $b\mapsto b$, which is not constant and has vanishing second differences.
\end{proof}

\begin{corollary}[given \cite{AC}, computed]\label{cor:exotic}
\begin{enumerate}[label=(\alph*)]
\item $\Sigma_b$ is not diffeomorphic to $S^4$, and has no metric of non-negative scalar curvature, for all $b\ne0$ with at most one exception. If there is an exception, $b$ is even and $\tri_b-1$ divides $3(1+2\xi)$.
\item Each $\Sigma_b$ is orientedly diffeomorphic to at most four of the $\Sigma_{b'}$, itself included. So infinitely many of the $\Sigma_b$ are pairwise not diffeomorphic.
\item If $b\not\equiv b'$ modulo $2$, there is no orientation preserving diffeomorphism $\Sigma_b\to\Sigma_{b'}$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) The map $b\mapsto\tri_b$ is injective on $\Z$, since $p=|1-4b|$ determines $b$. Suppose $m_b=0$ with $b\ne0$. Divide (\ref{eq:main}) by $\tri_b\neq0$ and multiply by $3$:
\[
3(1+2\xi)=-(3+5\xi+\eta)(\tri_b-1).
\]
The left side is odd. So $\tri_b-1$ is an odd divisor of it, and $\tri_b\equiv b$ is even. The right side is not zero, so $3+5\xi+\eta\ne0$ and $\tri_b$ is determined by $\xi,\eta$. Hence there is at most one such $b$. That $\delta(\Sigma_b)\ne0$ implies both statements is shown at the end of Section~\ref{sec:global}. (b) As a polynomial in $\tri_b$, $m_b$ has degree at most $2$ and is not constant. So for every $c\ge0$ each of the equations $m_b=\pm\frac c2$ has at most two solutions $\tri_b$. An unoriented diffeomorphism class contains at most two oriented ones. (c) $\frac12\delta$ modulo $2$ is an invariant.
\end{proof}

\begin{remark}\label{rem:two}
(a) The polynomial has a divisibility property: the difference of order $n$ of $b\mapsto2m_b$ is divisible by $2^n$, for every $n$. Indeed the differences of $\tri_b$ at $b=0$ are $0,1,4,0,\dots$, and those of $C_4$ are $0,0,5,20,16,0,\dots$.

(b) We have $m_1=1+2\xi$ and $m_{-1}=9+16\xi+2\eta$. So the two numbers $\delta(\Sigma_1)$ and $\delta(\Sigma_{-1})$ determine $(\xi,\eta)$ up to four possibilities, and with them the whole sequence. Every further value is then a test of the theorem.

(c) Modulo an odd prime $\ell$ the function $b\mapsto m_b$, with the signs of (\ref{eq:main}), is of finite type of degree at most $4$. Its period is $\ell$ for $\ell\ge5$ and divides $9$ for $\ell=3$.
\end{remark}

\subsubsection{The leading values}
The simplest possibility is $\xi=\eta=0$. Then $\delta(\Sigma_b)=2\tri_b^2=2b^2(2b-1)^2$, that is, $0,2,18,72,200,450$ for $b=0,1,-1,2,-2,3$, all $\Sigma_b$ with $b\ne0$ are exotic, and no two of them are orientedly diffeomorphic. This is Conjecture 3.9(b) of \cite{Wa}. We do not prove it, but we can say exactly what is missing.

\begin{proposition}[given \cite{AC}, computed]\label{prop:criterion}
Suppose that the model problem on the cone has no solution at the following six points $(\kappa;y_1,y_2;y_0,y')$, and at the points that are obtained from them by adding even integers to $y_0$ and $y'$:
\begin{gather*}
(\tfrac23;\tfrac16,\tfrac16;\tfrac23,\tfrac23),\quad(\tfrac23;\tfrac16,\tfrac16;\tfrac23,0),\quad(\tfrac12;\tfrac14,0;\tfrac12,0),\\
(\tfrac23;-\tfrac16,\tfrac16;\tfrac13,1),\quad(\tfrac23;-\tfrac16,\tfrac16;\tfrac13,0),\quad(\tfrac12;-\tfrac14,0;\tfrac12,1).
\end{gather*}
Then $\delta(\Sigma_b)=2\tri_b^2$ for all $b\in\Z$. Only finitely many of the shifts have to be considered.
\end{proposition}
The proof is at the end of Section~\ref{sec:chambers}, where we also describe a numerical search which found no solution at these points.

\subsubsection{The idea of the proof}\label{sec:idea}
The surgery removes a neighbourhood of $F$ and glues in a new one, whose middle torus is the \emph{core}. There are metrics on $\Sigma_b$ for which the core is a short torus, and then all solutions sit near the core. There the problem is two-dimensional. In a coordinate $\zeta$ with $\zeta^2=u^p$, where $u$ is normal to the core, the solutions live on a cone of angle $\kappa\pi$, $\kappa=\frac2p$. A solution has a holonomy around the tip of the cone, given by a point $y=(y_1,y_2;y_0,y')$ in the Lie algebra of the maximal torus of $G$. Since it comes from the closed manifold, $y$ takes only discrete values, the \emph{types}. Up to the symmetry $C$, which accounts for a factor $2$, they are
\begin{equation}\label{eq:types}
\begin{gathered}
y_1=\tfrac12-\tfrac{m_1}p,\quad y_2=\tfrac12-\tfrac{m_2}p,\quad y_0=\tfrac{n_0}p,\quad y'=\tfrac{n'}p,\\
0\le m_1\le p,\quad 1\le m_2\le p,\quad m_2\text{ odd},\quad n_0\equiv n'\equiv m_1+1\ \text{modulo }2 .
\end{gathered}
\end{equation}
The numbers $y_0,y'$ are called \emph{fluxes}. So the surgery coefficient enters only as the mesh $\frac1p$ of a lattice. The result is a formula
\begin{equation}\label{eq:sum}
\delta(\Sigma_b)=2|m_b|,\qquad m_b=\sum_y d\bigl(\tfrac2p,y\bigr)\qquad(b\ne0),
\end{equation}
where $d(\kappa,y)\in\Z$ is the signed number of solutions on the cone.

On the cone, $\kappa$ and $y$ are \emph{continuous} parameters, and $d(\kappa,y)$ does not change as long as the eight exponents of the linearised equations at the tip,
\begin{equation}\label{eq:eight}
\tfrac12-(y_1\pm y_0),\quad \tfrac12-(y_1\pm y'),\quad \tfrac12+y_1-2y_2\mp y_0,\quad \tfrac12+y_1+2y_2\mp y_0,
\end{equation}
stay at distance at least $\frac\kappa2$ from the even integers. If $N$ is one of the eight numbers, this reads $2k+\frac\kappa2\le N\le2k+2-\frac\kappa2$ for some integer $k$, which is linear in $(\kappa,y)$. So the allowed region is a union of convex polytopes, the \emph{chambers}. On the $j$-th chamber $d$ is a constant $c_j$, and
\begin{equation}\label{eq:chambers}
m_b=\sum_jc_j\,L_j(b),
\end{equation}
where $L_j(b)$ is the number of types with $p=|1-4b|$ in the $j$-th chamber, and \emph{the constants $c_j$ do not depend on $b$}. The gauge theory is in the numbers $c_j$, and the dependence on the surgery is in the numbers $L_j(b)$, which count lattice points in polytopes.

The steps are: metrics for all slopes (Section~\ref{sec:metrics}), the model with $p$ prongs (Section~\ref{sec:model}), all types occur on $\Sigma_b$ (Section~\ref{sec:real}), from the manifold to the model (Section~\ref{sec:global}), the comparison of signs (Section~\ref{sec:signs}), and the chambers and the count (Section~\ref{sec:chambers}). We give the arguments that are new in full or nearly in full. Where a proof follows \cite{AC} line by line, we say only what changes when three prongs are replaced by $p$.

\subsection{Metrics for all slopes}\label{sec:metrics}

\subsubsection{The core}
Let $F_L$ be the torus of \cite{AC} for their large parameter $L$, and $\Sigma_b(F_L)$ its fillings. In \cite[Thm.~14.11]{AC} the filling $\Sigma_1(F_L)$ gets a path of metrics that ends at a metric for which the core torus is short. We do the same for all slopes. Let $\lambda=\lambda_0+4z$. The new meridian is $z+b\lambda_0=(1-4b)z+b\lambda$, up to sign
\[
p\,z+j\,\lambda,\qquad p=|1-4b|,\quad j=-|b| .
\]
So $p+4j=\pm1$, and $p$ and $j$ are coprime. Choose a filling matrix $A$ with $A_{01}=j$, $A_{11}=p$, $\det A=1$. In \cite[Sec.~16]{AC} the case is $p=3$, $j=\pm1$.

Let $\hat\zeta$ be the coordinate normal to $F$, $\hat r=|\hat\zeta|$, and let $\theta_d,\theta_m$ be the angles along $\lambda$ and along the fibre circle $\mu$. Along the new meridian $\arg\hat\zeta$ turns by $p\pi$ and $\theta_d$ by $2\pi j$. So the angle that is constant on the meridian discs is
\[
\theta'=\theta_d-\frac{2j}p\arg\hat\zeta=\theta_d+\mathrm{tw}_b\arg\hat\zeta,\qquad \mathrm{tw}_b=\frac{2|b|}{|1-4b|}\in[\tfrac25,\tfrac23]\quad(b\ne0).
\]
For $b=1$ the twist $\mathrm{tw}_b$ is $\frac23$, as in \cite{AC}.

\begin{proposition}[given {\cite[Sec.~16]{AC}}]\label{prop:core}
Propositions 16.2 and 16.3 of \cite{AC} hold for all $b\ne0$, with constants that depend on $p$ and the following changes.
\begin{enumerate}[label=(\alph*)]
\item The radial change is $\zeta=\hat\zeta\,\exp\bigl((1-\mathrm{step}((64\hat r^2-1)/3))\log(2^p\hat r^{\,p-1})\bigr)$, so $|\zeta|=2^p\hat r^{\,p}$ near the core.
\item The angle is $\theta'$ as above, and the model metric is that of Section~\ref{sec:model} with $\kappa=\frac2p$.
\item The core chart is $(u,\theta',\theta_m)\mapsto\bigl(e^{i\theta_m},\,e^{ip\theta'},\,u\,e^{-iA_{10}\theta'}/4r_0^2\bigr)$, $r_0=\frac1{1000}$.
\item The tube is the model divided by a lattice. It is generated by a shift along $\mu$ and a screw motion that shifts along $\lambda$ and rotates $u$ by $2\pi A_{10}/p$. Its area is $4\pi^2\ell_p\ell_q/p$, where $\ell_p,\ell_q$ are the lengths along $\lambda$ and $\mu$.
\end{enumerate}
\end{proposition}
\begin{proof}
In (a), $\log(2^p\hat r^{\,p-1})<0$ for $\hat r\le\frac14$, so $|\zeta|$ is increasing in $\hat r$. For (c), let $u=|u|e^{i\theta_u}$. Since $\det A=1$, the filling map sends the point of the core chart to the point with $\hat\zeta=\frac12|u|^{1/2}e^{ip\theta_u/2}$ and $\theta_d=\theta'+j\theta_u$. So $\theta_d-\frac{2j}p\arg\hat\zeta=\theta'$ and $\zeta=u^{p/2}$, and the metric is smooth across the core. (d) Two points of the core chart have the same image exactly if $\theta'$ changes by $2\pi a/p$ and $\theta_u$ by $2\pi A_{10}a/p$, $a\in\Z$, and similarly for $\theta_m$.
\end{proof}
The rotation by $2\pi A_{10}/p$ generates all rotations of order $p$, since $A_{10}$ is prime to $p$. For $b=\pm1$ it can be taken to be the rotation by $2\pi/p$, as in \cite{AC}.

\begin{theorem}[given {\cite[Sec.~14--18, App.~E]{AC}}]\label{thm:metrics}
Theorem 14.11 of \cite{AC} holds for every $\Sigma_b$, $b\ne0$, with a tube with $p$ prongs. The constants depend on $b$, and $L$ has to be large depending on $b$ too.
\end{theorem}
\begin{proof}
The slope enters the metric at three places \cite[end of Sec.~18]{AC}: the matrix $A$, Section 16, and the term $\frac23\mathrm{Sn}(n)$ in \cite[Thm.~17.3]{AC}. The first two are Proposition~\ref{prop:core}. In the third, replace $\frac23$ by $\mathrm{tw}=\mathrm{tw}_b$. The coordinate on the base becomes $Z=Z_{\rm st}+2\pi i\,\mathrm{tw}\,s_6(1-\mathrm{stair}(u))$. Three things have to be checked.
\begin{itemize}
\item \emph{The fold.} It needs that $Z\circ r+\bar Z$ is imaginary and locally constant for $|n|\ge1$. It is $\pm2\pi i\,\mathrm{tw}$ for $\pm n\ge1$.
\item \emph{Positivity.} Only $\operatorname{Re}Z$, which does not change, enters the density where the twist is not locally constant. So the Laplacians in Lemmas E.4 and E.5 stay positive.
\item \emph{Bounds.} They come from compactness, with one more parameter $\mathrm{tw}$ in $[\frac25,\frac23]$.
\end{itemize}
In the tube, (17.6) becomes $\mathrm{gd}(n)/\ell_p+i(\theta_d+\mathrm{tw}\,\mathrm{Sn}\,n)$, which matches Proposition~\ref{prop:core}(b). The rest of the assembly does not meet the core.
\end{proof}

\subsubsection{The torus does not depend on \texorpdfstring{$L$}{L}}\label{sec:L}
The number $L$ is chosen after thresholds that depend on the slope, and in \cite{AC} manifolds for different data are never compared. So we have to show that we really have one sequence. The gluing datum and the collar in \cite[Thm.~17.3, 17.9]{AC} depend only on $L$ and on constants that are fixed before $L$ and do not depend on $b$. The twist appears in a coordinate on the base, and not in the datum. So for each admitted $L\ge L_*$ we have a double cover $Y_L$ with involution $\iota$, fixed torus $F_L$ and tube $a_L:T^2\times D^2\to Y_L$.

\begin{theorem}[given {\cite[Sec.~2, App.~B.1, E.1, E.5]{AC}}]\label{thm:L}
For all $L,L'\ge L_*$ there is a diffeomorphism $\varphi:Y_L\to Y_{L'}$ that commutes with $\iota$ and carries $a_L$ to $a_{L'}$ on a smaller tube. So the pairs $(S^4,F_L)$ are diffeomorphic for all $L$, by a map that preserves the loops $z,\lambda,\mu$, and $\Sigma_b(F_L)\cong\Sigma_b(F_{L'})$ as oriented manifolds for all $b\in\Z$.
\end{theorem}
\begin{proof}
Let $J$ be an open interval with compact closure in the range of admitted $L$. We build all $Y_L$, $L\in J$, at once, as a $5$-manifold $\mathcal Y$ with a map to $J$.

\emph{(1) Gluing.} The piece $M'$ and its face charts do not depend on $L$. The number $L$ enters through $e^{-L}$, the functions $\mathrm{lr}=1000\log|\cdot|/L$ and $S_L$, and the collar. All of them are smooth in $L$ and the point together. The estimates in the proof of \cite[Lemma~B.1(b)]{AC} are uniform for $L$ near a given value, so the open pieces for all $L$ form open subsets of $J\times\C^2$, on which the heights $h$ are continuous. The gluing maps are local diffeomorphisms that preserve $L$. The gluing criterion \cite[Lemma~2.5(b)]{AC} does not use the dimension, and its other hypotheses compare only points with the same $L$, where they hold by \cite[Prop.~2.8]{AC}. So the quotient $\mathcal Y$ is a $5$-manifold. It is Hausdorff because $h>-1$: no point can leave the strips when $L$ varies. The function $L$ is a submersion $\mathcal Y\to J$ with fibre $Y_L$.

\emph{(2) Properness.} By \cite[Lemma~2.10]{AC} every class contains a point of the set $P^c$ or a cell point with $|m|\le35$. Over a compact interval $[L_1,L_2]$ the depths of the points of $P^c$ are at most $4L_2$, so these points lie in a compact set by \cite[Lemma~2.2]{AC}. Hence the submersion is proper.

\emph{(3) Flow.} The maps $a_L$ form a smooth family of tubes. Lift $\partial_L$ to an $\iota$-invariant vector field on $\mathcal Y$ that is $a_*\partial_L$ on a smaller tube. Its flow is $\varphi$. The fillings are glued along $a_L$ by a formula that does not contain $L$, so $\varphi$ extends to them. A flow preserves the orientation of the fibres.
\end{proof}

\subsection{The model with \texorpdfstring{$p$}{p} prongs}\label{sec:model}

\subsubsection{The model and the parity theorem}
The model of \cite[Sec.~22]{AC} is $\R^2\times\C$, where $\R^2$ is the universal cover of the core torus. Solutions that do not depend on $\R^2$ are fields on the $\zeta$-plane, $\zeta=re^{i\theta}$, that are equivariant under $\zeta\mapsto-\zeta$. They consist of a connection $A'$, two Higgs fields $b$ and a spinor $\Phi$. There is an explicit solution $c_*$ on $H^2\times H^2$, built from a constant spinor, the \emph{seed} $\Phi_0$. At the tip the fields have a flat holonomy $y=(y_1,y_2;y_0,y')$, where $y_1,y_2$ are the components along the quaternion $j$ in the two factors $SU(2)$, which we identify with the unit quaternions. We write $n=(j,j;1,1)$. Let $A$ and $B$ be the asymptotic operators at the tip for the spinor and for the Higgs fields.

For odd $p\ge3$ open the cone from angle $2\pi/p$ to $\pi$ by
\[
\kappa=\frac{2+(p-2)\tau}{p},\qquad\tau\in[0,1],
\]
with the metrics of \cite[Sec.~22.1]{AC} otherwise unchanged. Let $w>0$ be the weight at the tip: the base connection is $O(r^w)$, the Higgs fields are $O(r^{-w})$ and the rescaled spinor is $O(1)$.

\begin{definition}\label{def:good}
Let $g>0$. The pair $(\tau,y)$ is \emph{$g$-good} if the eight numbers (\ref{eq:eight}) are at distance at least $\kappa/2$ from $2\Z$, and each $2y_i$ is an odd integer or at distance at least $g$ from the odd integers. A \emph{good path} is a segment of such pairs starting at $\tau=0$ that keeps $y_i$ fixed if $2y_i$ is odd.
\end{definition}

In \cite{AC} the values are $w=\frac1{10}$ and $g=\frac12$. For $p=5$ this gap is too large: for $y_1=y_2=\frac3{10}$ the number $2y_i=\frac35$ has distance $\frac25$ from $1$. So we need the parity theorem with other constants.

\begin{theorem}[given {\cite[Sec.~22]{AC}}]\label{thm:parity}
Let $p\ge3$ be odd, $0<g\le1$ and $0<w<\min(g,\frac4{3p})$. Then \cite[Thm.~22.4]{AC} holds for the family above, with weight $w$ and $g$-good pairs: the number of regular solutions modulo $2$ is the same at the two ends of a good path.
\end{theorem}
\begin{proof}
Only the arguments at the tip see $\kappa$, $w$ and $g$. We have $\frac2p\le\kappa\le1$, hence $w<\frac{2\kappa}3$. We list what is needed.

\emph{(1) Exponents.} By \cite[Lemma 22.3]{AC} the spectrum of $A$ consists of the translates by $2\Z$ of $\pm$ the eight numbers, and that of $B$ of $2\Z$ and $\pm2y_i+(2\Z+1)$. So $A$ has no eigenvalue in $(-\frac\kappa2,\frac\kappa2)$, and the nonzero eigenvalues of $B$ have modulus at least $g>w$. The weights $w$ and $-w$ are not eigenvalues of $B$, $0$ is not an eigenvalue of $A$, and $\ker B$ is constant along a good path.

\emph{(2) Decay of a solution.} The perturbing terms in the equation for the spinor have weight at least $\kappa-w>0$. As $A$ has no eigenvalue before $\frac\kappa2$, finitely many steps of the expansion (C) of Lemma 22.5 give $\Phi=O(1)$. Then the right side of the equation for $b$ has weight at least $\min(2\kappa-3w,\kappa)>0$. So $b$ converges to an element of $\ker B$ at a positive rate, and $A'=O(r^{2\kappa})$.

\emph{(3) Bounds and compactness.} The a priori bounds of Proposition 22.10 use $\kappa\le1$ and a positive lower bound for $\kappa$. The uniform bounds $A'=O(r^{2\kappa})$, $b=O(1)$, $\Phi=O(1)$ beat the weights by $2\kappa-w$, $w$ and $\frac\kappa2$, so nothing is lost at the tip.

\emph{(4) Fredholm of index $0$.} In Lemma 22.15 the remainder at the tip has to be small. The weight of each of its terms minus the weight of its row is one of $w$, $2$, $\kappa-w$, $2\kappa-3w$. All are positive exactly if $w<\frac{2\kappa}3$. The same inequalities suffice for the gauge group in Lemma 22.16.
\end{proof}
One can take $w=\frac1{2p}$ and $g=\min(\frac13,\frac2p)$. For $p=5$ this is the weight $\frac1{10}$ of \cite{AC}.

\subsubsection{Types}
The $p$ half turns of $\zeta$ that make one turn of $u$ give the condition that $\exp(p\pi y)n^{-p}$ is in $\Gamma$, up to a sign from the frame. Its solutions are the types (\ref{eq:types}), and those with $m_2$ even. The \emph{class} of a type is $(-1)^{m_2+1}$, and $C$ exchanges the classes. Types of class $+1$ without flux have $m_1,m_2$ odd. The type of the seed on the closed manifold, $m_1=m_2=1$ without flux, is denoted by $y_{00}$.

\begin{lemma}\label{lem:paths}
Let $p\ge3$ be odd and $g=\min(\frac13,\frac2p)$. Every type is $g$-good at $\tau=0$. Every type of class $+1$ without flux is joined by a good path to a good $y$ at $\tau=1$. The end is $y=0$ if $\frac{m_1}2<m_2<p-\frac{m_1}2$. Otherwise the end has some $y_i$ with $\sin\pi y_i\ne0$.
\end{lemma}
\begin{proof}
At a type the eight numbers are odd multiples of $\frac1p$, so their distance from $2\Z$ is at least $\frac1p=\frac\kappa2$. And $2y_i=1-\frac{2m_i}p$ is odd or at distance at least $\frac2p$ from the odd integers.

Without flux the numbers are $N_1=\frac12-y_1$, $N_2=\frac12+y_1-2y_2$ and $N_3=\frac12+y_1+2y_2$. A segment with good ends is good if each $N_i$ stays in one interval $(2k,2k+2)$, because the distance to $2\Z$ is concave there. We have $N_1\in(0,2)$ and $N_2+N_3\ge0$. If $N_2,N_3>0$, which is the condition on $m_1,m_2$, then $y_1,y_2\ne-\frac12$, and we can move to $y=0$. Otherwise we take the following ends:
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llll@{}}
\toprule
$y_1=y_2=-\frac12$ & $y_1=-\frac12<y_2$ & $y_2=-\frac12<y_1$ & $y_1,y_2$ free, $N_2<0$ or $N_3<0$\\ \midrule
$(-\frac12,-\frac12)$ & $(-\frac12,\pm\frac14)$, sign of $y_2\ne0$ & $(0,-\frac12)$ & $(-\frac13,\frac13)$ or $(-\frac13,-\frac13)$\\
\bottomrule
\end{tabular}
\end{center}
At these ends the $N_i$ have the same signs as for the type, distance at least $\frac12$ from $2\Z$, and $2y_i$ is fixed or at distance at least $\frac13$ from the odd integers.
\end{proof}
The last case is new. It occurs first for $p=5$ and $(m_1,m_2)=(3,1)$. Both coordinates can move, but $N_2$ cannot cross $0$, and this keeps the type away from $y=0$.

\begin{theorem}[given {\cite[Sec.~22--23]{AC}}]\label{thm:count}
In the model with $p$ prongs, for small generic perturbations supported far out, the number of regular solutions of class $+1$, over all types, is finite and congruent to $\frac{p^2-1}8$ modulo $2$.
\end{theorem}
\begin{proof}
The fluxes of solutions are bounded by Proposition 22.10, so finitely many types matter. The reflection of \cite[Lemma 23.7]{AC} shows that types with opposite fluxes have the same number modulo $2$. So only types without flux count. At $\tau=1$ the metric is that of $H^2\times H^2$. By \cite[Prop.~23.10]{AC} the only solution there is $c_*$, it is regular, and it occurs only if $\sin\pi y_1=\sin\pi y_2=0$. By Theorem~\ref{thm:parity} and Lemma~\ref{lem:paths} the number for a type is odd if and only if $\frac{m_1}2<m_2<p-\frac{m_1}2$.

It remains to count the pairs of odd $m_1,m_2\in\{1,\dots,p\}$ with this property. For odd $m_1<p$ the interval contains $p-m_1$ integers. The map $m_2\mapsto p-m_2$ exchanges the odd and the even ones, so $\frac{p-m_1}2$ of them are odd. For $m_1=p$ the interval is empty. The sum over $m_1=1,3,\dots,p-2$ is $1+2+\dots+\frac{p-1}2=\frac{p^2-1}8$.
\end{proof}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(138,36)(0,-9)
\put(0,0){\begin{picture}(24,30)
\put(0,0){\line(0,1){24}}\put(0,0){\line(2,1){24}}\put(0,24){\line(2,-1){24}}
\put(8.00,8.00){\circle*{1.3}}
\put(8.00,24.00){\circle{1.3}}
\put(24.00,8.00){\circle{1.3}}
\put(24.00,24.00){\circle{1.3}}
\put(12,-6){\makebox(0,0){\footnotesize $p=3$, $b=1$: $1$}}
\end{picture}}
\put(37,0){\begin{picture}(24,30)
\put(0,0){\line(0,1){24}}\put(0,0){\line(2,1){24}}\put(0,24){\line(2,-1){24}}
\put(4.80,4.80){\circle*{1.3}}
\put(4.80,14.40){\circle*{1.3}}
\put(4.80,24.00){\circle{1.3}}
\put(14.40,4.80){\circle{1.3}}
\put(14.40,14.40){\circle*{1.3}}
\put(14.40,24.00){\circle{1.3}}
\put(24.00,4.80){\circle{1.3}}
\put(24.00,14.40){\circle{1.3}}
\put(24.00,24.00){\circle{1.3}}
\put(12,-6){\makebox(0,0){\footnotesize $p=5$, $b=-1$: $3$}}
\end{picture}}
\put(74,0){\begin{picture}(24,30)
\put(0,0){\line(0,1){24}}\put(0,0){\line(2,1){24}}\put(0,24){\line(2,-1){24}}
\put(3.43,3.43){\circle*{1.3}}
\put(3.43,10.29){\circle*{1.3}}
\put(3.43,17.14){\circle*{1.3}}
\put(3.43,24.00){\circle{1.3}}
\put(10.29,3.43){\circle{1.3}}
\put(10.29,10.29){\circle*{1.3}}
\put(10.29,17.14){\circle*{1.3}}
\put(10.29,24.00){\circle{1.3}}
\put(17.14,3.43){\circle{1.3}}
\put(17.14,10.29){\circle*{1.3}}
\put(17.14,17.14){\circle{1.3}}
\put(17.14,24.00){\circle{1.3}}
\put(24.00,3.43){\circle{1.3}}
\put(24.00,10.29){\circle{1.3}}
\put(24.00,17.14){\circle{1.3}}
\put(24.00,24.00){\circle{1.3}}
\put(12,-6){\makebox(0,0){\footnotesize $p=7$, $b=2$: $6$}}
\end{picture}}
\put(111,0){\begin{picture}(24,30)
\put(0,0){\line(0,1){24}}\put(0,0){\line(2,1){24}}\put(0,24){\line(2,-1){24}}
\put(2.67,2.67){\circle*{1.3}}
\put(2.67,8.00){\circle*{1.3}}
\put(2.67,13.33){\circle*{1.3}}
\put(2.67,18.67){\circle*{1.3}}
\put(2.67,24.00){\circle{1.3}}
\put(8.00,2.67){\circle{1.3}}
\put(8.00,8.00){\circle*{1.3}}
\put(8.00,13.33){\circle*{1.3}}
\put(8.00,18.67){\circle*{1.3}}
\put(8.00,24.00){\circle{1.3}}
\put(13.33,2.67){\circle{1.3}}
\put(13.33,8.00){\circle*{1.3}}
\put(13.33,13.33){\circle*{1.3}}
\put(13.33,18.67){\circle{1.3}}
\put(13.33,24.00){\circle{1.3}}
\put(18.67,2.67){\circle{1.3}}
\put(18.67,8.00){\circle{1.3}}
\put(18.67,13.33){\circle*{1.3}}
\put(18.67,18.67){\circle{1.3}}
\put(18.67,24.00){\circle{1.3}}
\put(24.00,2.67){\circle{1.3}}
\put(24.00,8.00){\circle{1.3}}
\put(24.00,13.33){\circle{1.3}}
\put(24.00,18.67){\circle{1.3}}
\put(24.00,24.00){\circle{1.3}}
\put(12,-6){\makebox(0,0){\footnotesize $p=9$, $b=-2$: $10$}}
\end{picture}}
\end{picture}
\caption{Types without flux, $m_1$ and $m_2$ odd, in the coordinates $(\frac{m_1}p,\frac{m_2}p)$. The full dots lie in the triangle $\frac{m_1}2<m_2<p-\frac{m_1}2$ and are joined to $y=0$ by a good path. The circles are not. The triangle is fixed, and only the mesh of the lattice depends on $b$. The number of full dots is $\tri_b=1,3,6,10$.}\label{fig:types}
\end{figure}

Figure~\ref{fig:types} shows the types without flux.

\subsection{All types occur}\label{sec:real}

On the closed manifold only the types that are \emph{realised} \cite[Def.~24.9]{AC} count: there must be a gauge transformation that joins the canonical solution of type $y$ near the core to the given one outside. In \cite{AC} this is known for $y_{00}$, and for $\bar y$ if it holds for $y$, where $\bar y$ has the opposite fluxes. We show that all types are realised.

Let $X$ be a homotopy $4$-sphere with a tube $N\cong T^2\times D^2$ with $p$ prongs, and $W$ the part of $X$ outside a smaller tube. Let $c_X$ be the canonical solution, defined over $W$, and $\bar G=G/\Gamma$. Since $H^2(X;\Z/2)=0$, the bundle datum gives a principal $\bar G$-bundle $\bar P$ on $X$. Put $h_y=\exp(\pi y)n^{-1}$. On $N$ the bundle $\bar P$ has the constant cocycle $h_{y_{00}}$ \cite[Lemma 24.2]{AC}, up to central signs that are the same for all $y$. Let $\bar P_y$ be the bundle on $N$ with $h_{y_{00}}$ replaced by $h_y$. The map $g_y=\exp(-\theta(y-y_{00}))$ is an isomorphism $\bar P\to\bar P_y$ over $N\cap W$. Indeed $n$ commutes with $\exp(\theta y)$, and after one turn of $u$ the map is multiplied by $\exp(-p\pi(y-y_{00}))\in\Gamma$. Let
\[
\bar P^{(y)}=\bar P|_W\cup_{g_y}\bar P_y .
\]
In words: cut out the tube and glue it back with the holonomy of type $y$ around the core.

\begin{lemma}\label{lem:glue}
The type $y$ is realised if and only if $\bar P^{(y)}\cong\bar P$ over $X$.
\end{lemma}
\begin{proof}
An isomorphism $\Psi:\bar P^{(y)}\to\bar P$ consists of $\Psi_W$, a gauge transformation of $\bar P|_W$, and $\Psi_N:\bar P_y\to\bar P|_N$, with $\Psi_W=\Psi_Ng_y$ on $N\cap W$. The universal cover of $N$ is a ball, so $\Psi_N^{-1}$ lifts to an equivariant map $g^{\rm in}$ to $G$. Let $g_\alpha$ be local lifts of $\Psi_W$ and $c^{\rm out}=g_\alpha c_X$. This is a configuration over $W$, because $\Gamma$ acts trivially, and $g^{\rm in}g_\alpha=g_y$ modulo $\Gamma$. This is exactly a realisation. The converse reads the same argument backwards.
\end{proof}

\begin{lemma}\label{lem:level}
$\bar P^{(y)}$ and $\bar P$ have the same levels, for every type $y$.
\end{lemma}
\begin{proof}
The levels can be computed from any connection. On $W$ take the connection of $c_X$ on both bundles. On $\bar P_y$ take the reference field of \cite[Sec.~22.2]{AC}, which agrees with it for $r>1$. In the frame of $\zeta$ it is
\[
A_y=-y\,\chi_0\,d\theta+(1-\chi_0)\bigl(\alpha\,ds+\beta\,dt\bigr)\mathbf i ,\qquad \mathbf i=(i,i;0,0),
\]
with a cut-off $\chi_0(r)$, coordinates $s,t$ on $\R^2$, and functions $\alpha,\beta$ of $\zeta$ that do not depend on $y$. Near the core it is $-y\,d\theta$, which is smooth there in the frame of $u$. Write $\alpha'=(1-\chi_0)\alpha$, $\beta'=(1-\chi_0)\beta$. In one $SU(2)$ factor, with $y$ along $j$ and $\mathbf i$ along $i$,
\[
F=-y\,d\chi_0\wedge d\theta+\bigl(d\alpha'\,\mathbf i-\chi_0\alpha'd\theta\,[y,\mathbf i]\bigr)\wedge ds+\bigl(d\beta'\,\mathbf i-\chi_0\beta'd\theta\,[y,\mathbf i]\bigr)\wedge dt .
\]
There is no component along $ds\wedge dt$, so the first term does not contribute to $\langle F\wedge F\rangle$. The mixed terms vanish because $[y,\mathbf i]\perp\mathbf i$, and the last ones because $d\theta\wedge d\theta=0$. What remains is $-2|\mathbf i|^2\,d\alpha'\wedge d\beta'\wedge ds\wedge dt$, up to the convention for the sign. It does not contain $y$.
\end{proof}

\begin{theorem}\label{thm:real}
On a homotopy $4$-sphere with a tube with $p$ prongs as above, every type is realised, with or without flux and of either class.
\end{theorem}
\begin{proof}
Since $H^2(X;\pi_1\bar G)=0$, the $\bar G$-bundles on $X$ are classified by $\pi_3(\bar G)=\Z^2$, that is, by the two levels. By Lemma~\ref{lem:level}, $\bar P^{(y)}\cong\bar P$. Apply Lemma~\ref{lem:glue}.
\end{proof}

\subsection{From the manifold to the model}\label{sec:global}

After Theorem~\ref{thm:metrics} the manifold is seen only through the conditions of \cite[Sec.~14]{AC}. The emptiness results, the sandwich and the chain of degrees in \cite[Sec.~19--21]{AC} do not mention prongs, and nothing changes. Prongs enter in \cite[Sec.~23--25]{AC}, through the model metric and the lattice.

\begin{proposition}[given {\cite[Sec.~22--24]{AC}}]\label{prop:dict}
The dictionary \cite[Prop.~23.4]{AC} between weighted solutions of class $+1$ at $\tau=0$ and smooth solutions on the $u$-plane that are invariant under rotation by $2\pi/p$ holds for every odd $p\ge3$. So do the statements of \cite[Sec.~24]{AC}, for tube data with $p$ prongs.
\end{proposition}
\begin{proof}
The main points are the following.
\begin{itemize}
\item \emph{Extension over the core.} By part (2) of the proof of Theorem~\ref{thm:parity}, $A'=O(r^{4/p})=O(|u|^2)$, and $b$ and $\Phi$ are bounded. So the fields extend, and elliptic regularity gives smoothness.
\item \emph{Classes.} The frames of $u$ and $\zeta$ differ by a rotation that contributes the factor $n^{p-2}$. The conjugation $C$ multiplies $g_2$ by $i$, and $i$ anticommutes with $j^{\,p-2}$ because $p$ is odd. So $C$ exchanges the two classes.
\item \emph{The generator of the lattice.} It rotates $u$ by $2\pi q/p$ with $q\equiv A_{10}$ prime to $p$. Its cocycle is $h_y^q$ up to central signs. Since $q$ is invertible modulo $p$, equivariance under it is the same as invariance under $2\pi/p$ with isotropy $h_y$.
\item \emph{Averages.} In \cite[Thm.~24.6]{AC} the average over $\Z/3$ becomes one over $\Z/p$, and the periods are at most $p$ times the mesh.
\end{itemize}
The other arguments take place outside the core, or use only periodicity under translations and elliptic estimates on fixed domains.
\end{proof}

\begin{theorem}[given {\cite{AC}}]\label{thm:final}
Let $b\ne0$ and let $L$ be large enough, depending on $b$. Then $\Sigma_b(F_L)$ has a sandwich with a degree, and
\[
\delta(\Sigma_b(F_L))=2|m_b|,\qquad m_b\equiv\frac{p^2-1}8=b(2b-1)\equiv b\pmod2 .
\]
\end{theorem}
\begin{proof}
The chain is that of \cite[Prop.~26.1]{AC}. Theorem~\ref{thm:metrics} gives the path of metrics. By \cite[Thm.~19.14]{AC} there is a sandwich that ends where the path starts. By \cite[Thm.~21.6]{AC} its degree is carried to the pinned equations at the end of the path. There the proof of \cite[Prop.~25.4]{AC} gives the degree $\pm2k_+$, where $k_+$ is congruent modulo $2$ to the number of regular solutions of the realised types of class $+1$. By Theorems~\ref{thm:real} and~\ref{thm:count} this is $\frac{p^2-1}8$ modulo $2$.
\end{proof}

So $\delta(\Sigma_b)$ is defined for all $b$. For $b\ne0$ choose $L$ as large as Theorem~\ref{thm:final} requires. By Theorem~\ref{thm:L} the oriented manifold $\Sigma_b(F_L)$ does not depend on $L$. If $\delta(\Sigma_b)\ne0$, then $\Sigma_b$ is exotic, since all degrees on $S^4$ are $0$, for both orientations. By \cite[Cor.~26.2]{AC} it then has no metric of non-negative scalar curvature.

Theorem~\ref{thm:final} already shows, without signs and without a count of chambers, that $\Sigma_b$ is exotic for all odd $b$.

\subsection{Signs}\label{sec:signs}

Up to here solutions were counted modulo $2$. Now we count them with signs. Two types live on isomorphic bundles over $\Sigma_b$, by Theorem~\ref{thm:real}, but there is no isomorphism that is the identity outside the tube. In Donaldson's theory of orientations \cite{Do} exactly this produces signs. A complex structure that comes from the maximal torus of $G$ cannot be used to compare them. We use one that comes from the base and commutes with \emph{all} bundle isomorphisms.

\subsubsection{Two complex structures}
\emph{Forms.} A unit section $\omega$ of $\Lambda^+$ gives a complex structure $J$ on $T^*\otimes V$ and on $(\Lambda^0\oplus\Lambda^+)\otimes V$ that commutes with the symbol of $d^*+d^+$, for every real vector bundle $V$ \cite[Prop.~4.15]{AC}. It acts on the first factors only, so it commutes with every isomorphism of $V$. \emph{Spinors.} Let $\varepsilon$ be the generator of $U(1)_0$ on $R$ and of $U(1)'$ on $x$. It commutes with $G$ and with Clifford multiplication.

\begin{lemma}\label{lem:J}
On the tube $N$ let $\omega=e^0e^2+e^3e^1$ in the $\zeta$-frame. It is a smooth unit section over $N$, core included. It extends to a unit section of $\Lambda^+$ over $\Sigma_b\setminus\{x_0\}$, for any point $x_0$ outside $N$.
\end{lemma}
\begin{proof}
Near the core $e^0e^2$ is the area form of the $u$-plane, so $\omega$ is smooth there and invariant under the lattice. $\Lambda^+$ is trivial over the contractible manifold $\Sigma_b\setminus x_0$. So $\omega$ is a map $N\simeq T^2\to S^2$, of degree $d$, and its first Chern class is $\pm2d$. As a complex bundle $TN$ is the sum of a trivial line bundle and one with finite holonomy, so $d=0$. This is the only obstruction to an extension: the next one lies in $H^4(\Sigma_b\setminus x_0,N)=0$.
\end{proof}

\subsubsection{A relative sign}
Let $T_0,T_1$ be invertible first order elliptic operators as in \cite[Sec.~4.5]{AC}, on bundles $V_0,V_1$ over one manifold. Let $\varphi:V_1\to V_0$ be an isomorphism outside a set $N$, isometric and commuting with the symbols, such that $T_0-\varphi T_1\varphi^{-1}$ is compact there. Let $j_0,j_1$ be complex structures on $V_0,V_1$ near $N$ that commute with the symbols, with $\varphi j_1=j_0\varphi$ near the boundary of $N$. On $V_0\oplus V_1$ put
\[
\mathcal J=\cos2\theta\begin{pmatrix}0&-\varphi\\ \varphi^{-1}&0\end{pmatrix}+\sin2\theta\begin{pmatrix}j_0&0\\0&-j_1\end{pmatrix},
\]
with $\theta=0$ away from $N$ and $\theta=\frac\pi4$ on $N$. This is a complex structure that commutes with the symbol of $T_0\oplus T_1$. So $T_0\oplus T_1$ is complex linear modulo compact operators. Let $\langle T_0,T_1\rangle\in\{\pm1\}$ be its sign relative to an invertible $\mathcal J$-linear operator that differs from it by a compact one. Complex linear operators have sign $+1$, so this does not depend on the choice.

\begin{lemma}\label{lem:rel}
\begin{enumerate}[label=(R\arabic*)]
\item If $V_0=V_1$, $\varphi=1$, $j_0=j_1$ and $T_0-T_1$ is compact, then $\langle T_0,T_1\rangle$ is the relative sign $\rsgn(T_0,T_1)$ of the two operators.
\item It does not change if $(V_1,T_1,\varphi,j_1)$ is carried along by an isomorphism of $V_1$, nor under continuous deformation of the data with invertible operators.
\item $N$ can be enlarged, if $j_0,j_1$ extend and $\varphi j_1=j_0\varphi$ where $\varphi$ was defined.
\item If the indices are even, $\langle T_0,T_1\rangle\langle T_1,T_2\rangle=\langle T_0,T_2\rangle$ for compatible data. On direct sums the sign is multiplicative.
\end{enumerate}
\end{lemma}
\begin{proof}
(R1) $T_0\oplus T_0$ commutes with $\mathcal J$ for $\theta\equiv0$. Replacing $\theta$ by $t\theta$ joins this structure to $\mathcal J$. So $\langle T_0,T_0\rangle=1$, and the claim follows. (R2) and (R3) are clear by deformation.

\emph{An auxiliary automorphism.} Let $h$ be the automorphism of $V_i$ that is $-1$ away from $N$, $e^{\pi sj_i}$ on a collar where $s$ falls from $1$ to $0$, and $1$ on $N$. It has sign $+1$ on $T_i$: $-h$ has sign $+1$ by \cite[Lemma 4.12]{AC}, and $-1$ has sign $(-1)^{\operatorname{ind}T_i}=1$.

(R4) Consider $T_0\oplus T_1\oplus T_1\oplus T_2$ on $V_0\oplus V_1\oplus V_1'\oplus V_2$, where $V_1'$ is a second copy of $V_1$. The structure $\mathcal J_{01}\oplus\mathcal J_{1'2}$ gives $\langle T_0,T_1\rangle\langle T_1,T_2\rangle$, and $\mathcal J_{02}\oplus\mathcal J_{1'1}$ gives $\langle T_0,T_2\rangle$. On $N$ both are $\operatorname{diag}(j_0,-j_1,j_1,-j_2)$. Away from $N$ they are exchanged by the swap $\sigma$ of the summands $1$ and $2$, which are identified there. Let $g$ act on $V_1\oplus V_2$ by $\sigma$ away from $N$, by a path from $\sigma$ to $1$ in $U(2)$ on a collar, and by $1$ on $N$. Then $g$ carries the first structure to the second, and the two signs differ by the sign of $g$ on $T_1\oplus T_2$. Away from $N$, $\sigma$ is conjugate to $\operatorname{diag}(1,-1)$ by a path in $SO(2)$. So $g$ is homotopic to $1\oplus h$, up to a complex linear automorphism supported in the collar, and its sign is $+1$.
\end{proof}

\begin{lemma}[excision]\label{lem:exc}
Let $T_0,T_1$ be given over $Y$ and $T_0',T_1'$ over $Y'$, with $\varphi,\varphi'$ given outside $N\subset Y$ and $N\subset Y'$. Suppose that neighbourhoods $N^+$ of $N$ in $Y$ and $Y'$ are identified, together with all data, and that $T_0=\varphi T_1\varphi^{-1}$ outside $N$, and similarly for $T_i'$. Suppose that the norms of the four inverses are at most $K$, and that $N^+\setminus N$ contains a collar of width $a$. If $a\ge C(K)$, then $\langle T_0,T_1\rangle=\langle T_0',T_1'\rangle$.
\end{lemma}
\begin{proof}
Take functions $\psi^2+\tilde\psi^2=1$, with $\psi=1$ on $N$, $\psi=0$ outside $N^+$, and $|d\psi|,|d\tilde\psi|\le C/a$. For $(v,w)\in L^2(Y;V_0)\oplus L^2(Y';V_1')$ let
\[
S(v,w)=\bigl(\tilde\psi\,\varphi^{-1}v+\psi w\,,\ \psi v-\tilde\psi\,\varphi'w\bigr)\in L^2(Y;V_1)\oplus L^2(Y';V_0').
\]
$S$ is unitary, and $S(T_0\oplus T_1')S^{-1}$ differs from $T_1\oplus T_0'$ by terms of norm at most $C/a$. So for large $a$ the segment between them consists of invertible operators. In words: the two insides are exchanged between $Y$ and $Y'$.

Now consider the pair $(T_0\oplus T_1',\,T_1\oplus T_0')$ over $Y\sqcup Y'$, with $\Phi=\varphi\oplus\varphi'^{-1}$. Its sign is $\langle T_0,T_1\rangle\langle T_1',T_0'\rangle$. Carry the second operator back by $S$. The map $\Phi\circ S$ is $1\oplus-1$ outside $N^+$, and $S$ intertwines the complex structures on $N^+$. Enlarge $N$ to $N^+$ by (R3), and conjugate by the automorphism $h$ on $Y'$, which has sign $+1$. Then the identification becomes the identity outside $N^+$, and by (R1) the sign is $+1$. Finally $\langle T_1',T_0'\rangle=\langle T_0',T_1'\rangle$, because exchanging the two operators replaces $\mathcal J$ by $-\mathcal J$ and the complex index is $0$.
\end{proof}

\subsubsection{From \texorpdfstring{$\Sigma_b$}{Sigma} to the model}
Let $\hat z_0,\hat z_1$ be the glued zeros on $\Sigma_b$ from regular weighted solutions $c_0,c_1$ of types $y_0,y_1$ \cite[Lemma 24.12, Thm.~24.18]{AC}. We regard $\hat z_i$ as a configuration on $\bar P^{(y_i)}$. Outside the tube it is exactly $c_X$. Let $T_{\hat z_i}$ be the linearisations with gauge fixing, and $\Psi:\bar P^{(y_1)}\to\bar P^{(y_0)}$ an isomorphism. The relative sign of the two zeros is $\rsgn(T_{\hat z_0},\Psi T_{\hat z_1}\Psi^{-1})$. It does not depend on $\Psi$, because gauge transformations have sign $+1$ \cite[Prop.~4.14]{AC}.

\begin{proposition}[given {\cite[Sec.~24]{AC}}]\label{prop:XM}
With $\varphi=1$ outside the tube and $j=(J,\varepsilon)$ on the tube,
\[
\rsgn(T_{\hat z_0},\Psi T_{\hat z_1}\Psi^{-1})=\langle T_{\hat z_0},T_{\hat z_1}\rangle=\langle L_{c_0},L_{c_1}\rangle ,
\]
where $L_{c}$ is the operator of the model on the $u$-plane.
\end{proposition}
\begin{proof}
\emph{First equality.} Extend $J$ to $\Sigma_b\setminus x_0$ by Lemma~\ref{lem:J}. By (R3) we may enlarge $N$ to the complement of a small ball $B$ around $x_0$, with $\varphi=1$ on $B$. After a homotopy $\Psi=1$ on $B$. Now carry $T_{\hat z_1}$ along by $\Psi$. Since $J$ and $\varepsilon$ commute with $\Psi$, the structures do not change. By (R2) and (R1) we get the relative sign.

\emph{Second equality.} Let $M$ be the infinite tube, the quotient of $\C\times\R^2$ by the same lattice, with the fields $\tilde z_i$ of \cite[Lemma 24.12(b)]{AC}. They agree with $\hat z_i$ on the tube, whose radius is larger than $1/\vartheta$, where $\vartheta$ is the mesh of the lattice. The inverses of $T_{\hat z_i}$ and $T_{\tilde z_i}$ are bounded by a constant $K$ independent of $\vartheta$. This is the contradiction argument in the proof of \cite[Thm.~24.18(a)]{AC}. There it is used for elements of the kernel. We use it with a small right side $Tv$, which Lemma 24.17 allows, and which adds a multiple of $\int\chi^2|Tv|^2$ in Lemma 24.15. So Lemma~\ref{lem:exc} applies with a collar of width about $1/\vartheta$, and $\langle T_{\hat z_0},T_{\hat z_1}\rangle=\langle T_{\tilde z_0},T_{\tilde z_1}\rangle$.

On $M$ the operators are invariant under translations of $\R^2$. They split into $L_{c_i}$ on invariant fields and a part $T_i^\perp$ on fields with mean $0$ along $\R^2$. We show $\langle T_0^\perp,T_1^\perp\rangle=1$. Choose $\rho$ large compared with $K$, such that $\tilde z_i$ is canonical for $r\ge\frac\rho2$. By Lemma~\ref{lem:exc} we may replace the part $r>\rho$ by an end with bounded geometry, on which the derivatives along $\R^2$ are at least $c/\vartheta$, as they are on $r\le\rho$. Then all terms of order zero are bounded by a constant $K'$, while $\|T_i^\perp v\|\ge(c/\vartheta-K')\|v\|$. So for small $\vartheta$ the terms that do not commute with $\mathcal J$ can be removed linearly without losing invertibility, and the sign is $1$.
\end{proof}

\subsubsection{Signs in the model}
In the model $J$ is the structure $I_2$ of \cite{AC} on the forms. So $j=(I_2,\varepsilon)$ is defined on the whole cone, and at the tip it commutes with the limit operators for all $(\kappa,y)$. The sign $\langle L_{c_0},L_{c_1}\rangle$ is the same on the $u$-plane and in the weighted spaces of the cone. Indeed at a type the eigenvalues of $A$ are odd multiples of $\frac\kappa2$ and those of $B$ are in $\kappa\Z$, so no eigenvalue lies between the two weights. For a good pair $(\kappa,y)$ and a regular weighted solution $c$ put
\[
\epsilon(c)=\langle L_{c_*},L_c\rangle\in\{\pm1\},\qquad d(\kappa,y)=\sum_c\epsilon(c),
\]
where $c_*$ is the canonical solution at $(\kappa,y)=(1,0)$ and the sum is over the regular solutions for a small generic perturbation. This makes sense for \emph{all} good pairs, also in different chambers, since only the limits at the tip have to be invertible and commute with $j$.

\begin{theorem}[given {\cite{AC}}]\label{thm:signs}
$d(\kappa,y)$ is constant along good paths, $d(1,0)=1$ and $d(1,y)=0$ for good $(1,y)$ with $y\ne0$. For every $b\ne0$ the number $2\sum_yd\bigl(\frac2p,y\bigr)$, the sum over all types of class $+1$, is a degree of a sandwich on $\Sigma_b$. So $\delta(\Sigma_b)=2\bigl|\sum_yd(\frac2p,y)\bigr|$.
\end{theorem}
\begin{proof}
Along a good path the solutions of the perturbed equations form a manifold, proper over a ball times the interval. By (R1) and (R4) two solutions at the same $(\kappa,y)$ have $\epsilon(c_0)\epsilon(c_1)=\rsgn(L_{c_0},L_{c_1})$. So $\epsilon$ is the local degree for one orientation, and the count is constant. By \cite[Prop.~23.10, Lemma 23.8]{AC} the only solution at $\kappa=1$ is $c_*$, with $y=0$, and $\epsilon(c_*)=1$ by (R1).

On $\Sigma_b$ let $\hat z_0,\hat z_1$ belong to $c_0,c_1$. By Proposition~\ref{prop:XM} and (R4) their relative sign is $\epsilon(c_0)\epsilon(c_1)$. So each zero of class $+1$ counts $\epsilon(c)$ up to one common sign. All types are realised by Theorem~\ref{thm:real}. By \cite[Prop.~25.2]{AC} there are no other zeros of class $+1$, and $C$ gives the factor $2$ \cite[Prop.~5.11(e)]{AC}.
\end{proof}

\subsection{Chambers and the polynomial}\label{sec:chambers}

\subsubsection{The seed chamber}
The chamber that contains $y=0$ at $\kappa=1$ is called the \emph{seed chamber}. It is given by
\[
|y_0|,|y'|\le a-y_1,\qquad 2|y_2|+|y_0|\le a+y_1,\qquad a=\tfrac{1-\kappa}2 .
\]
By Theorem~\ref{thm:signs} its constant is $1$. If another chamber reaches $\kappa=1$, its constant is $0$.

\begin{lemma}[{\cite[Lemma 3.11]{Wa}}]\label{lem:seed}
For all $b\ne0$ the seed chamber contains exactly $\tri_b^2=6C_4+\tri_b$ of the types (\ref{eq:types}). Exactly $\tri_b$ of them have no flux.
\end{lemma}
\begin{proof}
Let $p=2s+1$, so $\tri_b=\frac{s(s+1)}2$. Put $m=m_1$ and $t=p-m_1-|p-2m_2|$. Since $a=\frac12-\frac1p$, the type lies in the seed chamber if and only if $|n_0|,|n'|\le m-1$ and $|n_0|\le t-1$. In particular $m,t\ge1$. If $m_2$ runs through the odd numbers from $1$ to $p-2$, then $|p-2m_2|$ takes each of the values $1,3,\dots,p-2$ exactly once, and for $m_2=p$ we have $t\le0$. So for given $m$ the number $t$ takes each value with $1\le t\le2s-m$ and $t\equiv m$ modulo $2$ exactly once. Given $m$ and $t$, there are $m$ choices for $n'$ and $\min(m,t)$ choices for $n_0$, since $n_0\equiv n'\equiv m+1\equiv t+1$ modulo $2$. For the pairs with $m+t=2k$, where $k=1,\dots,s$, we get by symmetry
\[
\sum_{m+t=2k}m\min(m,t)=\frac12\sum_{m+t=2k}(m+t)\min(m,t)=k\sum_{m+t=2k}\min(m,t)=k\cdot k^2 .
\]
The sum over $k$ is $1^3+2^3+\dots+s^3=\tri_b^2$. A type without flux exists for given $(m,t)$ if and only if $m$ and $t$ are odd. There are $k$ such pairs with $m+t=2k$, and the sum over $k$ is $\tri_b$.
\end{proof}

\subsubsection{All chambers}
\begin{proposition}[computed]\label{prop:chambers}
Up to shifts of the fluxes by even integers there are $50$ chambers that contain types. For all $b\ne0$:
\begin{enumerate}[label=(\alph*)]
\item The seed chamber contains $\tri_b^2$ types.
\item $29$ other chambers reach $\kappa=1$. They contribute $0$.
\item $20$ chambers end at $\kappa=\frac12$ or $\frac23$. We do not know their constants. They contain $C_4$, $3C_4$, $3C_4+\tri_b$, $5C_4+b(b-1)$ or $5C_4+b(3b-1)$ types, four chambers each.
\end{enumerate}
\end{proposition}
\begin{proof}
The list of chambers, the values of $\kappa$ where they end and the numbers of types for $0<|b|\le37$ come from a computation. We show that the formulas hold for all $b$. In the coordinates $(m_1,m_2,n_0,n')$ a chamber at $\kappa=\frac2p$ is a polytope whose inequalities have integral coefficients and right sides of the form $a_ip+a_i'$. As a polytope in the coordinates $(\kappa,y)$ each of the $21$ chambers in (a) and (c) has no vertex with $0<\kappa<\frac12$; this is a finite computation with the facets. So the combinatorial type of the slices is constant for $0<\kappa<\frac12$, that is, for all $p\ge5$. The denominators of the vertices of a slice divide the $4\times4$ minors of the coefficients, whose least common multiple divides $8$, and the parity conditions give another factor $2$. So for $p\ge5$ the number of points is a quasi-polynomial in $p$ of degree at most $4$ whose period divides $16$, that is, $4$ in $b$ for each sign of $b$. It is determined by five values in each of the four classes. The computation covers at least nine values in each class. The remaining case $p=3$, $b=1$, is included in the computation.
\end{proof}

\subsubsection{Three symmetries}\label{sec:sym}
Recall $R=(R_1,R_2)$ and $x=(x_1,x_2)$, where $U(1)_0$ rotates the pair $R_1,R_2$ and $U(1)'$ the pair $x_1,x_2$. Let $\mathsf R$ be the reflection of \cite[Lemma 23.7]{AC}, and
\[
\mathsf S:(R_1,R_2,x)\mapsto(1,i;1,1)\cdot(R_1,-R_2,x),\qquad \mathsf S':(R,x_1,x_2)\mapsto(R,x_1,-x_2).
\]

\begin{lemma}[given {\cite[Sec.~22, 23]{AC}}]\label{lem:sym}
They fix $c_*$ and carry the weighted problem for $(\kappa,y)$ to the one for $(\kappa,y^*)$, where $y^*$ is
\[
(y_1,y_2;-y_0,-y'),\qquad (y_1,-y_2;-y_0,y'),\qquad (y_1,y_2;y_0,-y')
\]
for $\mathsf R,\mathsf S,\mathsf S'$. Good pairs go to good pairs.
\end{lemma}
\begin{proof}
$\mathsf S$ and $\mathsf S'$ are constant orthogonal maps of $V$ that commute with the quaternionic structure, normalise $G$ and preserve its four factors. So they preserve the equations. They fix the seed, because $C\Phi_0=(1,i;1,1)\Phi_0$ \cite[Lemma 4.10(d)]{AC} and the seed has $x_2=0$. On the maximal torus $\mathsf S$ inverts $U(1)_0$ and the circle of $SU(2)_2$, and $\mathsf S'$ inverts $U(1)'$. The eight numbers are permuted.
\end{proof}

\begin{lemma}[given {\cite[Sec.~4.5, 22]{AC}}]\label{lem:symsign}
The symmetries preserve signs: $d(\kappa,y^*)=d(\kappa,y)$ for all good pairs.
\end{lemma}
\begin{proof}
Let $\mathsf K$ be one of them. By (R2), $\epsilon(\mathsf Kc)$ is the sign $\langle L_{c_*},L_c\rangle$ computed with $j'=\mathsf K^{-1}j\,\mathsf K$ in place of $j$. This is $j$ with the sign changed on one block $V'$: on the forms for $\mathsf R$, on $R$ for $\mathsf S$, and on $x$ for $\mathsf S'$. We show that this does not change the sign.

We have to compare the orientations of the determinant line of $L_{c_*}\oplus L_c$ given by the structures $\mathcal J$ and $\mathcal J'$ built from $j$ and $j'$. They agree away from the tip. By excision we may replace everything away from the tip by a half cylinder, and the operators by $\partial_\varrho+Q_i(\varrho)$, $\varrho=-\log r$, block diagonal and $j$-linear, that join the limit operators at the tip to one fixed operator. There we may take $\theta\equiv\frac\pi4$. The two orientations are the complex ones for $j\oplus-j$ and $j'\oplus-j'$. They differ by $(-1)^k$, where $k$ is the sum of the complex indices on $V'$, that is, modulo $2$ the spectral flow on $V'$ between the two limit operators.

This flow is $0$ on each block, because the spectra are symmetric. For the spinors the eigenvalues in a block come in pairs with opposite sign \cite[Lemma 22.3]{AC}. So when one of them crosses the weight $0$, the other crosses it in the other direction. For the forms the spectrum of $B$ is symmetric, and the weights of the two rows are $w$ and $-w$, so the flows in the two rows cancel.
\end{proof}

\begin{proposition}[computed]\label{prop:orbits}
Up to shifts of the fluxes by even integers, the symmetries permute the $20$ undecided chambers with six orbits.
\begin{center}\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}cccll@{}}
\toprule
orbit & chambers & ends at $\kappa$ & a point $y$ at the end & types in the orbit\\ \midrule
$A$ & $4$ & $\frac23$ & $(\frac16,\frac16;\frac23,\frac23)$ & $20C_4+4\tri_b$\\
$B$ & $4$ & $\frac23$ & $(\frac16,\frac16;\frac23,0)$ & $12C_4+2\tri_b$\\
$E$ & $2$ & $\frac12$ & $(\frac14,0;\frac12,0)$ & $2C_4$\\
$F$ & $4$ & $\frac23$ & $(-\frac16,\frac16;\frac13,1)$ & $12C_4+2\tri_b$\\
$G$ & $4$ & $\frac23$ & $(-\frac16,\frac16;\frac13,0)$ & $20C_4+4\tri_b$\\
$H$ & $2$ & $\frac12$ & $(-\frac14,0;\frac12,1)$ & $2C_4$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\subsubsection{The polynomial}
Chambers in one orbit have the same constant, by Lemma~\ref{lem:symsign}. Let $c_A,c_B,c_E,c_F,c_G,c_H$ be the constants of the orbits, each the sum over all shifts of the fluxes by even integers. These sums are finite, since the fluxes of solutions are bounded. Put
\begin{equation}\label{eq:xieta}
\xi=2(c_A+c_G)+c_B+c_F,\qquad \eta=c_B+c_F+c_E+c_H .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
That $\delta(\Sigma_b)$ is defined is Theorem~\ref{thm:final}. Let $b\ne0$. By Theorem~\ref{thm:signs}, $\delta(\Sigma_b)=2|m_b|$ with $m_b$ as in (\ref{eq:sum}). Since $d$ is constant on chambers, we have (\ref{eq:chambers}), and we insert the counts of Lemma~\ref{lem:seed} and Propositions~\ref{prop:chambers} and~\ref{prop:orbits}. Shifts of the fluxes do not change the counts. The seed chamber gives $6C_4+\tri_b$. The orbits give
\[
(c_A+c_G)(20C_4+4\tri_b)+(c_B+c_F)(12C_4+2\tri_b)+(c_E+c_H)\,2C_4 .
\]
The coefficient of $\tri_b$ in the sum is $1+4(c_A+c_G)+2(c_B+c_F)=1+2\xi$. The coefficient of $C_4$ is
\[
6+20(c_A+c_G)+12(c_B+c_F)+2(c_E+c_H)=6+10\xi+2\eta .
\]
This is (\ref{eq:main}). For $b=0$ both sides are $0$, since $\delta(S^4)=0$. Since $C_4$ is an integer, $m_b\equiv\tri_b\equiv b$ modulo $2$.
\end{proof}

There are two checks. The parity agrees with Theorem~\ref{thm:final}, which does not use signs. And for $b=0$ we have $p=1$ and $\kappa=2$, which is outside the range $\kappa\le1$ of the argument, but the polynomial vanishes at $b=0$, as it must for $S^4$. The model with one prong is studied in \cite[App.~F]{AC}, where the count is even, in agreement with this.

\begin{proof}[Proof of Proposition~\ref{prop:criterion}]
The constant of a chamber can be computed at any of its points, and the six points are ends of chambers in the six orbits. If there is no solution at a point, the constant is $0$. So under the assumption all six constants vanish, and $\xi=\eta=0$. Then $m_b=\tri_b+6C_4=\tri_b^2$. For large shifts there are no solutions, by the bound on the fluxes in Proposition 22.10.
\end{proof}

\subsubsection{A numerical search}\label{sec:num}
A solution is a zero of the energy
\[
I(c)=\int\bigl(2|D\Phi|^2+|F^+-t\mu|^2_{1/t}\bigr)\mathrm{vol}\ \ge0
\]
over fields with the given holonomy at the tip that approach $c_*$, where $\mu$ is the moment map and $t$ the couplings. In the preparation of \cite{Wa} we minimised $I$ on a polar grid, with $24$ points on a circle and $26$ in the radius, by a Levenberg--Marquardt method, starting from a reference field and from random fields. The table shows the smallest values found. The last column is the smallest value for the shifted fluxes that were tried.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccccc@{}}
\toprule
 & $\kappa$ & $y$ & reference start & random start & shifts\\ \midrule
seed, $p=3$ (solution exists) & $\frac23$ & $(\frac16,\frac16;0,0)$ & 0.0007 & 0.0001 & \\
seed chamber, $p=5$ (exists) & $\frac25$ & $(\frac1{10},-\frac1{10};\frac15,\frac15)$ & 0.0007 & 0.0001 & \\
\midrule
orbit $A$ & $\frac23$ & $(\frac16,\frac16;\frac23,\frac23)$ & 7.94 & 8.09 & 17.25\\
orbit $B$ & $\frac23$ & $(\frac16,\frac16;\frac23,0)$ & 5.07 & 6.69 & 16.74\\
orbit $E$ & $\frac12$ & $(\frac14,0;\frac12,0)$ & 1.33 & 1.34 & 10.81\\
orbit $F$ & $\frac23$ & $(-\frac16,\frac16;\frac13,1)$ & 6.20 & 6.40 & 24.65\\
orbit $G$ & $\frac23$ & $(-\frac16,\frac16;\frac13,0)$ & 2.64 & 2.73 & 13.25\\
orbit $H$ & $\frac12$ & $(-\frac14,0;\frac12,1)$ & 5.23 & 5.55 & 16.40\\
\bottomrule
\end{tabular}
\end{center}
The method finds the solution where it must exist. In the six undecided orbits the energy stays far above the error of the grid. One caution is needed. A grid can tear the gauge field near the tip and so leave the prescribed holonomy, and then the energy can come close to $0$ without a solution. This happened for random starts in five of the six orbits. We therefore used the radial gauge near the tip and discarded fields whose holonomy jumps between neighbouring circles.

This is evidence that $\xi=\eta=0$. It is \emph{not a proof}: minimisation gives upper bounds for the infimum, few starting fields were tried, the random runs were stopped before they had converged, the grid is coarse, and we have no lower bound. No theorem in this paper uses it.

\section{The invariant \texorpdfstring{$\nu$}{nu} modulo 3}\label{sec:nu}

We turn to our second example. First we describe the spheres $E_j$ and the values of $\nu$ that are known without gluing (Sections~\ref{sec:Ej} to~\ref{sec:threed}). Then we solve the local problem on the neck (Section~\ref{sec:local}), and derive the finite type property from gluing along $T^3$ (Section~\ref{sec:glue}). 

From here on $\ell$ denotes the slopes of caps and not a prime, and $p$ denotes a slope on a $3$-torus.

\subsection{The monopole degree and the spheres \texorpdfstring{$E_j$}{Ej}}\label{sec:Ej}

\subsubsection{What is known}
The monopole equations of \cite{D} have the gauge group $SU(2)_A\times SU(2)_B\times SU(2)_C\times SU(2)_D$, and a spinor in $S^+\otimes W$ with $W=U_A\otimes U_B\otimes U_C\otimes\R^3_D$, where $U$ is the standard representation. The \emph{charge} $q=(q_A,q_B,q_C,q_D)$ consists of the four instanton numbers, and $q_*=(-1,-1,-1,0)$. A metric on a homotopy $4$-sphere $X$ gives a \emph{clean endpoint} if there are no solutions at the charges below $q_*$ and the solutions at $q_*$ form a compact set with trivial effective stabilisers. Then the signed count at $q_*$ is defined.

\begin{fact}[{\cite{D,E}}]\label{in:nu}
\begin{enumerate}[label=(\alph*)]
\item There is a rational valued function $\nu$ on homotopy $4$-spheres, which in general depends on choices. If $X$ carries a clean endpoint, $\nu(X)$ is its degree, whatever the choices. If $X$ has a metric of positive scalar curvature, then $\nu(X)=0$. In particular $\nu(S^4)=0$.
\item If $\nu(X)\neq0$, the Yamabe invariant satisfies $Y(X)\le-8\sqrt2\,\pi$.
\item The sphere $E$ of \cite{E} has a clean endpoint, and $\nu(E)\equiv\pm1$ modulo $3$. Modulo $3$ the degree is equal to the degree of \emph{reduced equations} with group $SU(2)\times S^1$ and spinors in $\mathrm{Sym}^3U\oplus(U\otimes\R^2)$.
\end{enumerate}
\end{fact}
The degrees in \cite{E} are determined up to sign. Therefore we work with $\nu^2$ modulo $3$, which takes the values $0$ and $1$, as we worked with $\delta^2$. Where a clean endpoint exists, $\nu^2$ modulo $3$ is an invariant that does not depend on choices. So it is a partial invariant in the sense of Definition~\ref{def:partial}, defined on the spheres with a clean endpoint and on those with a metric of positive scalar curvature.

\subsubsection{The construction of \texorpdfstring{$E$}{E}}
The sphere $E$ is built from a fixed piece $N$, four \emph{bars} and four \emph{caps} $T^2\times D^2$ \cite[Sec.~4]{E}, see \cite[Sec.~2.4.5]{Wa} for a description in our language. The piece $N$ is the complement of the ten boundary curves and one exceptional curve in a blow-up of $\overline{\mathcal M}_{0,5}$. Its boundary is cut into eight \emph{seams}, circle bundles over pairs of pants, and each bar joins two seams. Three bars are products of a circle, a pair of pants and an interval. The fourth one, the \emph{crossed bar}, is
\[
S^1_w\times\mathcal F\times I,
\]
where $\mathcal F$ is a once-punctured torus and $w$ is the axial circle. In \cite{Wa} it appears as $S^1\times H(\beta)$, where $H(\sigma)$ is the exterior of a $2$-string link $\sigma$ and $\beta$ is the full twist.

Let $\beta\subset\mathcal F$ also denote the curve along which the crossing takes place, and $T=S^1_w\times\beta$ the torus in the middle of the crossed bar. Let $m$ be the meridian curve for which the filling $m=\beta$ gives back $E$. For $j\in\Z$ let $E_j$ be the result of filling the complement of $T$ such that $\beta=m^j$, that is, such that $m^j\beta^{-1}$ bounds. In the language of \cite{Wa} $E_j$ has the bar $S^1\times H(\beta^j)$ with $j$ full twists. So $E_1=E$, and $E_0$ has the bar of the trivial string link. The caps can be glued in with other slopes: if $m_i$ is the meridian of the $i$-th cap, we let $m_i+\ell_i$ bound, with $\ell_i$ in the first homology $\Z^2$ of its fibre. We write $E_j(\ell)$, $\ell=(\ell_0,\dots,\ell_3)\in\Z^8$, and $E(\ell)=E_1(\ell)$.

\begin{theorem}[{\cite[Thm.~2.19]{Wa}, given the gluing data of \cite{E}}]\label{thm:Ezero}
$E_0(\ell)\cong S^4$ for all $\ell$.
\end{theorem}
In \cite{Wa} this is stated for $\ell=0$. The proof compresses the tori in the boundaries of the caps by solid tori in the complement of the fixed piece, and the slopes of the caps play no role in it \cite[Lemmas 2.20, 2.21]{Wa}. So it gives the statement for all $\ell$.

Let $T_0\subset S^4$ be the torus $T$ in $E_0=E_0(0)$, with direction $m$. Then $E_j$ is the surgery of multiplicity $j$ on $T_0$.

\begin{theorem}[given \cite{E}]\label{thm:allslopes}
For all $j$ and $\ell$ the manifold $E_j(\ell)$ is a homotopy $4$-sphere. So $T_0\subset S^4$ with direction $m$ is an admissible torus with sequence $\{E_j\}$.
\end{theorem}
\begin{proof}
The Euler characteristic is $2$, so we need the group to be trivial. We follow the computation of the group of $E$ in \cite{E} and point out what changes. Let $H$ be the image of $\pi_1(N)$. Let $p_0,q_0$ be the two curves of the punctured torus $\mathcal F$ at one face of the crossed bar, with $q_0=p_0\beta$.

The group of the closed manifold is the normal closure of $H$: modulo $H$ the curves $p_0$ and $p_0m$, which are seam classes at the two faces, are trivial. So $m=1$ and $\beta=m^j=1$, and the four relations of the caps kill the loops through the bars. The group is perfect, since in the homology of the complement of $T$ in the closed manifold, which is generated by $\beta$, we have $m=0$. In \cite{E} it is shown that $[H,H]$ is cyclic and central in $H$. That argument uses only $N$, the three product bars and one cap, and it applies here.

The step to check is that the loops along the strips of the crossed bar normalise the seam groups. The group of this bar is generated by $w,p_0,m$ with $w$ central, and $q_0=p_0m^j$. The seam groups at its two faces are $\langle w,p_0,c\rangle$ and $\langle w,p_0m,c\rangle$ with the commutator $c=p_0q_0^{-1}p_0^{-1}q_0$ of the boundary loop. Both are abelian, by the same part of the argument of \cite{E}. So $c$ commutes with $p_0$ and $p_0m$, hence with $m$, and $c$ is central in the group of the bar. Conjugation by $q_0$ multiplies $p_0$ by $c^{\pm1}$, and so does conjugation by $m^j$. So $q_0$ normalises $\langle w,p_0,c\rangle$. The loop at the other face is $q_0m=(p_0m)m^j$, and conjugation by it multiplies $p_0m$ by $c^{\pm1}$. So it normalises $\langle w,p_0m,c\rangle$. The rest of the proof in \cite{E} applies without change.
\end{proof}
We have also confirmed this for $|j|\le4$ by coset enumeration in the quotient by $[H,H]$.

\begin{remark}\label{rem:knotted}
We do not know whether $T_0$ is $\pi_1$-null in the direction $m$. This is why we introduced admissible tori. A computer calculation with the gluing data of \cite{E} gives the Alexander polynomial $t^2+t-1$ for the complement of $T_0$. So, in contrast to the torus $F$ of \cite{AC}, $T_0$ is already topologically knotted. The value at $t=1$ is $1$, as it has to be for a torus with infinitely many homology spheres in its sequence. We do not use this calculation.
\end{remark}

\begin{theorem}[given the gluing data of \cite{E}]\label{thm:conj}
There is $\ell^*\in\Z^8$ such that for all $j$ and $\ell$ there is an orientation preserving diffeomorphism $E_{-j}(\ell)\cong E_j(\ell^*-\ell)$.
\end{theorem}
\begin{proof}
Complex conjugation on $\overline{\mathcal M}_{0,5}$ preserves the orientation and all boundary curves, and lifts to the blow-up at a real point. So it acts on $N$. On each seam, a circle times a pair of pants, it inverts the circle and reflects the pants, preserving each cuff. It acts by $-1$ on $H_1(N)$ and on all classes that enter the gluing relations. These relations are linear, so the gluing maps of a product bar commute, up to isotopy, with the product of the inversion of $S^1$, the reflection of the pants and the identity of $I$. So conjugation extends over the three product bars.

For the crossed bar there is a reflection $r$ of $\mathcal F$ which reverses $p_0$ and preserves $\beta$ with its direction, and which restricts to the reflection of the pants $\mathcal F\setminus p_0$. So conjugation extends by the inversion of $S^1_w$, $r$ and the identity of $I$. This map preserves $T=S^1_w\times\beta$. It reverses the normal direction of $\beta$ in $\mathcal F$ and preserves the direction of $I$, so it inverts $m$. Hence it takes the filling $\beta=m^j$ to $\beta=m^{-j}$. On each boundary torus it is $-1$ on the fibre and preserves the base direction. So it takes $m_i+\ell_i$ to $m_i+\ell^*_i-\ell_i$ for some $\ell^*$ that does not depend on $\ell$ or $j$, and it extends over the caps.
\end{proof}

\subsection{All refillings of \texorpdfstring{$E$}{E}}\label{sec:refill}

In this section we prove Theorem~\ref{thm:B}. No gluing along $T^3$ is used. The metrics of \cite{E} on $E$ depend on a parameter $\Lambda\to\infty$. Outside a compact part of a K\"ahler--Einstein surface everything collapses with bounded curvature. A cap is a disk of bounded geometry times a flat torus whose two radii are of order $\Lambda^{-1}$, a product near the rim of the disk. In \cite{E} only bounded geometry and small volume of the caps are used. So one can change the disk.

\begin{proposition}[given \cite{E}]\label{prop:necks}
For every $\ell\in\Z^8$ and $\Lambda\ge\Lambda_0(\ell)$ there is a metric $g_\Lambda$ on $E(\ell)$ such that the caps have scalar curvature $\ge0$, positive somewhere, the metric on the complement of the caps does not depend on $\ell$, and $\int_{E(\ell)}(R_g^-)^2\to128\pi^2$ as $\Lambda\to\infty$. Flat necks $T^3\times[0,R]$ of any length can be inserted around the cap cores with the same properties.
\end{proposition}
\begin{proof}
Keep the metric of \cite{E} up to the place where it is a product of a flat annulus and a constant flat torus of size $\Lambda^{-1}$. Choose the disk so that it continues as a flat cylinder $S^1\times[0,R]$ of fixed circumference and ends in a rounded hemisphere. For one of the caps the metric of \cite{E} is not of this form: there the disk is part of a product of two strips and is calibrated. But the base of that product is flat, and in its middle part both circles have length $O(\Lambda^{-1})$. Choose a unit disk there, make the torus metric constant on it, and proceed in the same way. This changes the metric on a set of volume $O((1+R)\Lambda^{-2})$.

For the filling along $m_i+\ell_i$ let the torus fibration over the hemisphere carry a connection $A$ with curvature $F_A$ of total flux $\ell_i$, supported where the hemisphere has curvature bounded below. On the neck $A$ is flat, and its holonomy around the circle is translation by a lattice vector, which is trivial. So the neck is isometric to the one for $\ell_i=0$, by the shear that takes $m_i$ to $m_i+\ell_i$. The scalar curvature of the cap is
\[
s_{\text{cap}}=s_{\text{disk}}-\tfrac14\Lambda^{-2}|F_A|^2 ,
\]
with $|F_A|$ measured by the fixed metrics, and it is $\ge0$ for $\Lambda\geq\Lambda_0(\ell)$. The necks and caps contribute nothing to $\int(R_g^-)^2$, and the remaining part is as in \cite{E}.
\end{proof}

\begin{corollary}[given \cite{D,E}]\label{cor:clean}
Every refilling $E(\ell)$ carries a clean endpoint. So $\nu(E(\ell))$ does not depend on choices. Moreover $Y(E(\ell))\ge-8\sqrt2\,\pi$, with equality if $\nu(E(\ell))\ne0$.
\end{corollary}
\begin{proof}
The calibrated energy estimate of \cite{E} needs only that the region where the modified equations are not calibrated has small volume and bounded geometry. We include the modified parts of the caps in that region. The added volume is $O(\Lambda^{-2})$ for fixed $\ell$, and at the cap with the long edge the bound of \cite{E} is $O(\Lambda^{-2}(1+\log\Lambda)^2)$. Both are $o(\Lambda^{-1})$, as required. So charge pinning applies to $E(\ell)$ as it does to $E$: there are no solutions at lower charge, the solutions at $q_*$ form a compact set, and they are close to the canonical spinor on the calibrated region, which gives trivial effective stabilisers. For the last statement, $Y\ge-\|R_g^-\|_2$ for each metric, and Input~\ref{in:nu}(b) is the opposite inequality.
\end{proof}

In \cite{E} the reduced degree of $E$ is computed by cutting $E$ into a calibrated piece, which contributes one regular solution, and three \emph{polygon caps} $P_{01},P_2,P_3$, whose boundary develops through a total turning angle $3\pi$, $2\pi$, $2\pi$. Here $P_{01}$ is obtained from two caps that are joined through the crossed bar. The degrees of the polygon caps are $\pm1$ modulo $3$.

\begin{theorem}[given \cite{E}]\label{thm:flux}
Let $P$ be one of the polygon caps with its canonical boundary collar, and let $D_P(\ell)$ be its reduced Dirichlet degree when the torus fibration over the disk has flux $\ell\in\Z^2$. For $\Lambda\ge\Lambda_0(\ell)$ we have $|D_P(\ell)|=|D_P(0)|$.
\end{theorem}
\begin{proof}
\emph{Step 1: invariant fields.} The torus $T^2$ acts on the cap by translations, freely and by isometries, also when the flux is not zero, since the metric is $g_D+\Lambda^{-2}|d\theta+A|^2$ with $A$ pulled back from the disk. The cap is still a product $T^2\times D^2$ as a $T^2$-manifold, so the index vanishes in every torus weight \cite[``torus index'']{E}. By \cite[``fixed degree'']{E} the degree is equal, not only congruent, to the degree of the problem for translation-invariant fields. The bundles with their translation lifts are pulled back from the disk. In the collar the lift is given by the canonical frames, which do not involve $\ell$.

\emph{Step 2: scaling the flux.} An invariant field consists of a connection, two Higgs fields and spinors on the disk. The flux enters the equations only through the curvature $F_A$, by terms of the form $\Phi\cdot F_A$ and a zeroth-order term in the Dirac operator. These terms make sense for the connection $sA$ with any real $s\in[0,1]$, although $sA$ is the connection of a torus bundle with integral flux only for special $s$. On the collar $F_A=0$. A flat connection $sA$ with nontrivial holonomy is not seen by invariant fields, so the equations on the collar do not depend on $s$.

\emph{Step 3: compactness.} The energy estimate of \cite{E} is the integral of a pointwise identity and uses Stokes' theorem on the disk for invariant forms. The relative characteristic number is zero, because the difference from the reference connection is a globally defined invariant form. The flux changes the local geometry by $O(\Lambda^{-1})$, and the volume of the region where the equations are not calibrated stays $O(\Lambda^{-2})$. So the estimates hold uniformly in $s$, and the solutions stay in a compact set and near the canonical field on the collar. Bubbles cannot form in invariant fields at fixed $\Lambda$, because the energy in a ball of radius $r$ is $O(r^2)$. So the degree is the same for $s=0$ and $s=1$.
\end{proof}

\begin{corollary}[given \cite{D,E}]\label{cor:allexotic}
For every $\ell\in\Z^8$ we have $\nu(E(\ell))\equiv\pm1$ modulo $3$. So every refilling $E(\ell)$ is an exotic $4$-sphere with Yamabe invariant $-8\sqrt2\,\pi$. The same holds for all $E_{-1}(\ell)$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:clean} the refilling has a clean endpoint. The cutting and alignment arguments of \cite{E} take place outside the disks of the caps, apart from the joining of two caps to $P_{01}$, where the fluxes add. So the reduced degree is $\pm D_{01}(\ell_0\oplus\ell_1)D_2(\ell_2)D_3(\ell_3)$, which is $\pm D_{01}(0)D_2(0)D_3(0)$ by Theorem~\ref{thm:flux}. This is $\pm1$ modulo $3$ by \cite{E}. The last statement follows from Theorem~\ref{thm:conj}.
\end{proof}

This is Theorem~\ref{thm:B}. In the language of Section~\ref{sec:theory} the four cap cores of $E$ form an admissible link for any choice of directions, and \emph{along this link, which has the family $\Z^4$ for given directions, $\nu^2$ modulo $3$ is of finite type of degree $0$}. This is a partial finite type statement for links with several components and all directions. It does not use gluing. The cap cores lie in the part of $E$ that collapses, and $\nu$ modulo $3$ does not see them. What it sees is the torus $T_0$, where it changes from $0$ to $\pm1$.

\subsection{The sequence \texorpdfstring{$E_j$}{Ej} and three-manifolds}\label{sec:threed}

\subsubsection{The cutting hypothesis}
The crossed bar of $E_j$ is $S^1_w\times M_j$, where $M_j$ is $\mathcal F\times I$ surgered along $\beta$ with slope $\beta=m^j$.

\begin{proposition}[given \cite{D,E}]\label{prop:bigj}
For all $j$ and $\ell$ we have $Y(E_j(\ell))\ge-8\sqrt2\,\pi$, with equality if $\nu(E_j(\ell))\ne0$.
\end{proposition}
\begin{proof}
The manifold $M_j$ agrees with the product $\mathcal F\times I$ near its ends and near $\partial\mathcal F\times I$. In the middle of the bar the construction of \cite{E} has an axial circle of length $O(\Lambda^{-3/2})$, up to a factor of at most $\Lambda^{1/5}$, and a transverse surface that has been widened to bounded geometry. There we insert a fixed compact metric on $M_j$, times the circle. This adds a volume $O(\Lambda^{-13/10})$ with bounded curvature, and the part where the surface varies costs $O(\Lambda^{-13/10})$ as in \cite{E}. So $\int(R_g^-)^2$ still tends to $128\pi^2$. The rest is as in Corollary~\ref{cor:clean}.
\end{proof}

\begin{hypothesis}[Cutting]\label{hyp:cut}
Charge pinning and the cutting theorem of \cite{E} hold for the $E_j(\ell)$ with the metrics of Proposition~\ref{prop:bigj}, for every $j$.
\end{hypothesis}
This is plausible. These results use volume $o(\Lambda^{-1})$ and bounded local geometry on the part that is not calibrated, and we have both. We have not checked every constant.

\begin{proposition}\label{prop:threed}
Assume Hypothesis~\ref{hyp:cut}, given \cite{D,E}. Then every $E_j(\ell)$ has a clean endpoint. Let $K_j\subset E_j(\ell)$ be the union of $S^1_w\times M_j$ and the two caps $P_0,P_1$ that it joins, cut off in the calibrated collars.
\begin{enumerate}[label=(\alph*)]
\item The circle $S^1_w$ acts freely on $K_j$ by isometries, and $K_j\cong S^1_w\times M_j$.
\item $\nu(E_j(\ell))\equiv\pm D(j)$ modulo $3$, where $D(j)$ is the degree of the reduced equations on $K_j$ with canonical boundary values.
\item $D(j)$ is the degree of the $S^1_w$-invariant problem. This is a problem on the $3$-manifold $M_j$ for a connection $a$ and a Higgs field $\varphi$ with group $SU(2)\times S^1$ and a spinor $\psi$ in $\mathrm{Sym}^3U\oplus(U\otimes\R^2)$, with equations of the form
\[
F_a=*(d_a\varphi)+\mu(\psi),\qquad D_a\psi+\varphi\cdot\psi=0 .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The fibre tori of $P_0$ and $P_1$ contain the circle $w$. So translation along $w$ acts on both caps and agrees with the action on the bar. The quotient of $P_0$ is a solid torus whose core is the curve $p_0$. It is attached to $M_j$ along the annulus around $p_0$ on one face, a longitudinal annulus. So attaching it does not change $M_j$. The same holds for $P_1$ on the other face. The circle bundle is trivial, since $M_j$ is a handlebody and $H^2(M_j)=0$. (b) The complement of $K_j$ consists of a calibrated piece and the caps $P_2,P_3$, which have degree $\pm1$. (c) The index vanishes in every weight of $S^1_w$ by \cite[``torus index'']{E}, and effective stabilisers are trivial. So \cite[``fixed degree'']{E} applies to the circle action and gives equality of the degrees.
\end{proof}

So everything that depends on $j$ is a count on $M_j$ with fixed data on $\partial M_j$.

\subsubsection{Twist knots}
\begin{proposition}\label{prop:twist}
$M_j$ is the complement of a genus one Seifert surface of the twist knot $K_j$, the boundary of the plumbing of an annulus with $j$ full twists and a Hopf band. With the Seifert matrix $\left(\begin{smallmatrix}j&1\\0&-1\end{smallmatrix}\right)$ the Alexander polynomial of $K_j$ is, up to units, $j\,t-(2j+1)+j\,t^{-1}$, and its Casson coefficient is $a_2(K_j)=-j$. So $K_0$ is the unknot, and $K_{-1}$, $K_1$ are a trefoil and the figure eight knot.
\end{proposition}
\begin{proof}
$\mathcal F$ is a neighbourhood $A$ of $\beta$ with one band that joins the two sides of $A$. So $\mathcal F\times I$ is $A\times I$ with a product $1$-handle attached at the sutures $\partial A\times I$. Surgery on the core of $A\times I$ with slope $\beta=m^j$ gives a solid torus with $H_1$ generated by $m$, in which the sutures wind $j$ times. This is the complement of an annulus with $j$ full twists. Attaching a product $1$-handle that joins the two sutures is the effect of plumbing a Hopf band on the complement. For the Seifert matrix $V$ we have $\det(V-tV^{T})=-j(1-t)^2+t$. Divide by $t$ to get the normalised polynomial $1-j(t-2+t^{-1})$.
\end{proof}

\begin{proposition}\label{prop:torsion}
Let $\mathcal F_-\subset\partial M_j$ be one face. The torsion of the pair $(M_j,\mathcal F_-)$ is, up to units, $1+m+\dots+m^{j-1}$ for $j>0$, similarly for $j<0$ with sign $-1$, and $0$ for $j=0$. Its value at $m=1$ is $j$. For the fillings $m=\beta^k$ the torsion is $1$, for every $k$.
\end{proposition}
\begin{proof}
$\pi_1(M_j)$ is free on $p_0,m$, and $\pi_1(\mathcal F_-)$ is free on $p_0,\beta$ with $\beta=m^j$. The torsion is the determinant of the matrix of Fox derivatives, which is $\partial(m^j)/\partial m$. For $m=\beta^k$ the inclusion of $\mathcal F_-$ is an isomorphism on $\pi_1$.
\end{proof}

By Friedl, Juh\'asz and Rasmussen \cite{FJR} this torsion is the Euler characteristic of the sutured Floer homology of $M_j$, the relative form of the Seiberg--Witten count with canonical boundary values. So it is the abelian version of $D(j)$. We compare it with the known values of $\nu$, which were obtained by quite different arguments.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccl@{}}
\toprule
filling of $T$ & torsion at $1$ & reduced degree mod $3$ & source for the degree\\ \midrule
$m=\beta^k$, all $k$ & $1$ & $\pm1$ & Dehn twists are invisible \cite{E}\\
$\beta=1$ & $0$ & $0$ & $E_0\cong S^4$ (Theorem~\ref{thm:Ezero})\\
$\beta=m^{\pm1}$ & $\pm1$ & $\pm1$ & Corollary~\ref{cor:allexotic}\\
$\beta=m^j$, $|j|\ge2$ & $j$ & see Section~\ref{sec:glue} & --\\
\bottomrule
\end{tabular}
\end{center}
In the first row, for $|k|\ne1$, the degree is the reduced degree of \cite{E} on a closed manifold that is not a homotopy sphere. The two columns agree wherever both are known. In this picture the sequence $E_j$ corresponds to the sequence of twist knots $K_j$, or to the homology spheres $S^3_{+1}(K_j)$ with Casson invariant $a_2(K_j)=-j$. The standard sphere corresponds to the unknot, and $E$ to the figure eight knot. This is the closest analogy that we know between the two finite type theories, and it suggests that $\nu$ plays the part of the Casson invariant.

\subsection{Slow solutions on \texorpdfstring{$T^3\times[0,\infty)$}{T3 x [0,oo)}}\label{sec:local}

\subsubsection{Walls}
Let $X_0$ be the complement of a neighbourhood of $T$ in $E_j$. It does not depend on $j$. To count solutions on the fillings of $X_0$ we have to understand solutions on $X_0$ with a long neck $T^3\times[0,\infty)$. Flat connections on $T^3$ for the group $SU(2)\times S^1$ of the reduced equations are
\[
\mathcal R=\{(x,y)\in(\R/\Z)^3\times(\R/\Z)^3\}/(x,y)\sim(-x,y),
\]
where $x$ and $y$ are the holonomies in the two factors. We use the basis $m,\beta,w$ of $H_1(T^3)$ and the spin structure that is periodic in all directions. Let $p\in\Z^3$ be a primitive class. If $p$ bounds a disk, spinors are antiperiodic along $p$. So the flat connections that extend over the filling $D^2\times T^2$ form
\[
H_p=\{p\cdot x=\tfrac12,\ p\cdot y=0\}.
\]
The weights of the spinor representation $\mathrm{Sym}^3U\oplus(U\otimes\R^2)$ are $\pm x,\pm3x,\pm x\pm y$. The Dirac operator on $T^3$ has a kernel if one of them vanishes, that is, on the \emph{walls} $3x=0$ and $x=\pm y$. Off the walls solutions converge exponentially. The dimension of $\mathcal R$ is $6$ and that of $H_p$ is $4$. So the solutions on $X_0$ should form a surface $S$ with a map to $\mathcal R$, and the count on the filling should be the intersection number $S\cdot H_p$. If $S$ is closed, this is a quadratic form in $p$. But at the walls solutions decay slowly, and $S$ can have ends there. To see which ends occur we need the local problem.

\subsubsection{The model}
Near a flat connection on $T^3$ the slow part of the equations on the neck is an ordinary differential equation for constant fields $z=(a,\varphi)$. Here $a$ is a triple of elements of the Lie algebra of the stabiliser and $\varphi$ is a harmonic spinor. It is the gradient flow $z'=-\nabla f(z)$ of the homogeneous cubic function
\[
f(a,\varphi)=\det(a)+\tfrac12\bigl\langle\varphi,\ i\textstyle\sum_k\sigma_ka_k\,\varphi\bigr\rangle .
\]
Let $\mathcal W$ be the set of solutions that converge to a flat connection near the given one, and $K\subset\mathcal W$ the set of those that converge to the given one. The surface $S$ is locally the intersection of $\mathcal W$ with the solutions that extend over $X_0$. So for generic choices $S$ meets $K$ in codimension $\dim\mathcal W-\dim K$.

At a point where only one pair of weights vanishes, $a\in\R^3$ and $\varphi\in\C^2$. If $a=\alpha e$ with a unit vector $e$ and $\varphi$ is in the decaying eigenspace of $e$, then up to normalisation $\alpha'=-\frac12\rho^2$, $\rho'=-\alpha\rho$ with $\rho=|\varphi|$. So $C=\alpha^2-\frac12\rho^2$ is constant. The solutions with $C>0$ and $\alpha>0$ converge to $\sqrt C\,e$, and those with $C=0$ to zero. So $K=\{C=0\}$ is the boundary of $\{C\ge0\}$. \emph{The codimension is one, and $S$ can have boundary curves on the walls that are stable under perturbation.} The question is where such a curve can pass from one wall to another. Two walls meet only at points with $3x=0$ or $2x=0$: the walls $x=y$ and $x=-y$ meet where $2x=0$, and the others meet where $3x=0$.

\begin{lemma}\label{lem:slow}
Let $f$ be a homogeneous cubic polynomial on $\R^n$ and $z(t)\ne0$ a solution of $z'=-\nabla f(z)$ with $z(t)\to0$ as $t\to\infty$. Then $t\,z(t)$ converges to a point $c\neq0$ with $\nabla f(c)=c$. Let $m(c)$ be the number of eigenvalues of $\Hess f(c)$ that are smaller than $1$, and suppose that the set of all such $c$ is compact. Then the set $K$ of these solutions satisfies
\[
\dim K\le n-\min_c m(c).
\]
\end{lemma}
\begin{proof}
Write $z=r\omega$ with $|\omega|=1$, and let $g$ be the restriction of $f$ to the unit sphere. Since $\nabla f(z)\cdot z=3f(z)$,
\[
r'=-3r^2g(\omega),\qquad \omega'=-r\,\nabla g(\omega).
\]
Along the solution $f$ decreases to $0$ and is not constant, so $g(\omega(t))>0$ for all $t$. Hence $r$ decreases, and $s=-\ln r$ is a new time that goes to $\infty$. In this time
\[
\frac{d\omega}{ds}=-\frac{\nabla g}{3g},\qquad \frac{dg}{ds}=-\frac{|\nabla g|^2}{3g}.
\]
So $g$ decreases to a limit $g_\infty\ge0$. Suppose $g_\infty=0$. The function $g$ is analytic on a compact manifold, so by {\L}ojasiewicz's inequality \cite{Loj} there are $C>0$ and $\theta<1$ with $|\nabla g|\ge C\,|g|^\theta$ where $|g|$ is small. Then $dg/ds\le-\frac{C^2}3\,g^{2\theta-1}$. Since $2\theta-1<1$, a solution of this inequality reaches zero in finite time $s$. This contradicts $g>0$ for all $s$. So $g_\infty>0$. The equation for $\omega$ is then, up to a bounded change of time, the gradient flow of an analytic function, and by {\L}ojasiewicz's theorem $\omega$ converges to a critical point $\omega_\infty$ of $g$. From $r'=-3r^2g$ we get $t\,r\to1/(3g_\infty)$. With $c=\omega_\infty/(3g_\infty)$ we have $\nabla f(c)=c$.

For the dimension, $K$ is $\R_{>0}$ times the set of points $\omega$ on the sphere whose flow line converges to one of these critical points. By compactness finitely many centre-stable manifolds contain all such flow lines near their limits. The centre-stable manifold at $\omega_\infty$ has codimension equal to the number of negative eigenvalues of the Hessian of $g$ on the sphere. This Hessian is a positive multiple of $\Hess f(c)-1$ on the tangent space, and in the direction of $c$ the eigenvalue of $\Hess f(c)$ is $2$. So the codimension is $m(c)$.
\end{proof}
So slower decay than $1/t$ is impossible, for every homogeneous cubic function.

\subsubsection{The points of order two}
At $2x=0$, $x=y\ne0$, the stabiliser is $U(2)$, and the harmonic spinors are $S^+\otimes U\otimes\R^2$. We use quaternions. Let $e_1,e_2,e_3$ be the imaginary units. The $\mathfrak{su}(2)$ part of the connection is a real $3\times3$ matrix $A=(A_{kl})$, the central part is an imaginary quaternion $b=\sum b_ke_k$, and the spinor is a pair $\varphi_1,\varphi_2$ of quaternions. So $n=9+3+8=20$, and
\begin{equation}\label{eq:fmodel}
f=\det A+\tfrac14\sum_{k,l}A_{kl}\sum_{i=1,2}\langle\varphi_i,\,e_k\varphi_ie_l\rangle+w_0\,\langle\varphi_2,\,b\varphi_1\rangle .
\end{equation}
The constant $w_0>0$ is the ratio of the couplings of the two factors of the group. It depends on the normalisation of the metrics. We do not need its value.

\begin{theorem}[No corners at points of order two]\label{thm:ordertwo}
For every $w_0>0$ and every $c\ne0$ with $\nabla f(c)=c$, at least $9$ of the $20$ eigenvalues of $\Hess f(c)$ are smaller than $1$. So the solutions that converge to the point $2x=0$, $x=y\neq0$, form a set $K$ with $\dim K\le11$. Since $\dim\mathcal W=14$ (eight dimensions for the limit, six for the decaying modes), its codimension in $\mathcal W$ is at least $3$.
\end{theorem}
\begin{proof}
\emph{Step 1: normal form.} The equation $\nabla f(c)=c$ reads
\begin{gather*}
A_{kl}=\operatorname{cof}(A)_{kl}+\tfrac14\sum_i\langle\varphi_i,e_k\varphi_ie_l\rangle,\qquad b_k=w_0\,\langle\varphi_2,e_k\varphi_1\rangle,\\
\varphi_1=\tfrac12\sum A_{kl}\,e_k\varphi_1e_l-w_0\,b\varphi_2,\qquad
\varphi_2=\tfrac12\sum A_{kl}\,e_k\varphi_2e_l+w_0\,b\varphi_1 .
\end{gather*}
The function $f$ is invariant under $\varphi_i\mapsto h\varphi_ig$ for unit quaternions $g,h$, with the corresponding rotations of $A$ and $b$, and under rotations of the pair $(\varphi_1,\varphi_2)$. By a rotation of the pair we get $\langle\varphi_1,\varphi_2\rangle=0$. Then unit quaternions bring us to $\varphi_1=r\ge0$ and $\varphi_2=s\,e_3$, $s\ge0$. If one of them is zero we take $s=0$. Now $b=w_0rs\,e_3$, and the spinor term in the equation for $A$ is $\operatorname{diag}(\sigma-\varrho,\sigma-\varrho,-\sigma-\varrho)$ with $\varrho=r^2/4$, $\sigma=s^2/4$.

If $r>0$, the imaginary part of the equation for $\varphi_1$ says that $A$ is symmetric. If also $s>0$, the $e_1$ and $e_2$ parts of the equation for $\varphi_2$ give $A_{13}=A_{23}=0$. So with the symmetry that is left we may assume $A=\operatorname{diag}(a_1,a_2,a_3)$, with
\begin{equation}\label{eq:diag}
\begin{gathered}
a_1=a_2a_3+\sigma-\varrho,\qquad a_2=a_1a_3+\sigma-\varrho,\qquad a_3=a_1a_2-\sigma-\varrho,\\
1=-\tfrac12(a_1+a_2+a_3)+4w_0^2\sigma\ \ (r>0),\qquad 1=\tfrac12(a_1+a_2-a_3)+4w_0^2\varrho\ \ (s>0).
\end{gathered}
\end{equation}
Subtracting the first two equations gives $(a_1-a_2)(1+a_3)=0$.

\emph{Step 2: all solutions.} Put $\theta=1/(2w_0^2)$.
\begin{enumerate}[label=(\Roman*)]
\item $r=s=0$. Then $b=0$ and $A=\operatorname{cof}A\neq0$, so $A\in SO(3)$, and we take $A=1$.
\item $r>0$, $s=0$. The three $a_i$ play the same role and $a_1+a_2+a_3=-2$. If all are equal, $a_i=-\frac23$ and $r^2=\frac{40}9$. If not, two of them are $-1$ and the third is $0$, and $r^2=4$.
\item $r,s>0$, $a_1=a_2=a$. The last two equations give $a=2w_0^2(\sigma-\varrho)$, and the first gives $a(1-a_3)=\sigma-\varrho$. Either $a=0$, $\sigma=\varrho=1/(1+4w_0^2)$, $a_3=-2\varrho$; or $a_3=1-\theta$, $\sigma-\varrho=a\theta$, $\sigma+\varrho=\frac12\theta(3-\theta)$, $a^2=\frac12(2-\theta)(1+\theta)$. The second case needs $\varrho,\sigma>0$, which means $\theta<1$ or $\frac53<\theta\leq2$.
\item $r,s>0$, $a_1\ne a_2$. Then $a_3=-1$, and $d=a_1+a_2=\sigma-\varrho$ satisfies $d=4w_0^2d$. Either $d=0$, $\sigma=\varrho=\frac14\theta$ and $a_1^2=1-\frac12\theta$, so $\theta<2$; or $w_0=\frac12$, $\{a_1,a_2\}=\{d,0\}$ with $|d|\le1$.
\end{enumerate}
In particular the set of all $c$ is compact.

\emph{Step 3: the Hessian.} In the coordinates $A_{kl},b_k,\varphi_1,\varphi_2$ the Hessian is a sum of small blocks. Table~\ref{tab:hess} gives the characteristic polynomials and the number of roots below $1$ that can be read off from them, using that a real quadratic polynomial with negative value at $0$ has a negative root.

In the second case of (III) three blocks contribute at least $2$ roots each: $-2$ and $\theta-1$; and twice $-2$ and a root $\le0$ of $x^2+(\theta-1)x+(\theta-2)(\theta+1)$. The remaining block has the root $2$ and a factor $h(x)$ of degree $5$ with
\[
h(1)=-(\theta-2)^2(\theta-1)(\theta+1)(3\theta-5).
\]
This is not zero for $0<\theta<1$ and for $\frac53<\theta<2$. All roots of $h$ are real. So on each interval the number of roots of $h$ below $1$ is constant. At $\theta=\frac12$ and $\theta=\frac95$ it is $4$. So there are at least $10$. At $\theta=2$ the solution is the one with $a=0$.
\end{proof}
\begin{table}[ht]
\centering\small
\begin{tabular}{llc}
\toprule
case & characteristic polynomials of the blocks & roots $<1$\\ \midrule
(I) & $(x-2)(x+1)^2,\ \ [x^2-1]^3,\ \ [x]^3,\ \ [(x+\frac32)(x-\frac12)^3]^2$ & $16$\\[2pt]
(II), equal & $(x-2)(x-\frac23)^2(x+\frac73),\ \ [(x-1)(x+2)(x-\frac23)]^3,$ & $\ge12$\\
 & $[x^2+\frac13x-\frac{40}9w_0^2]^3,\ \ x-1$ & \\[2pt]
(II), not equal & $x(x-2)(x^2+x-3),\ \ x(x-1)(x+2),\ \ [(x-1)^2(x+2)]^2,$ & $\ge9$\\
 & $[x^2-4w_0^2]^2,\ \ x^2+x-4w_0^2,\ \ x-1$ & \\[2pt]
(III), $a=0$ & $x(x-2)(x+1)\,g_1^2\,g_2,\ \ (x-1)\,g_1^2\,g_2,$ & $\ge10$\\
 & $[x(x-1)^2(x+2)((1+4w_0^2)x+2)]^2$ & \\[2pt]
(IV), $d=0$ & $(x-2)(x+1)(x^2+x-\theta)(x^2-x-1+\frac12\theta),$ & $\ge10$\\
 & $(x-1)^2(x^2+x-\theta),\ \ [x(x-1)^2(x+1)(x+2)]^2$ & \\[2pt]
(IV), $w_0=\frac12$ & $x(x-2)(x-1)(x+1)(x^2+x-2-d^2),\ \ (x-1)^3(x+2),$ & $\ge9$\\
 & $x(x-1)^2(x+1)(x+2),\ \ (x-1)^2(x+2)(x^2+x-d^2)$ & \\
\bottomrule
\end{tabular}
\medskip
\caption{Hessians at the critical points. Here $g_1=(1+4w_0^2)x-2$ and $g_2=(1+4w_0^2)x+4w_0^2+3$, and $[\ ]^k$ means $k$ equal blocks.}\label{tab:hess}
\end{table}

For $w_0>\frac12$ the bound is sharp: in the second case of (II) exactly $9$ eigenvalues are smaller than $1$. The polynomials were computed exactly by computer algebra. As an independent check we searched for solutions from random starting points, and found no others (Section~\ref{sec:computed}).

The other points of order two are those with $2x=0$, $x\neq0$ and $y$ not equal to $\pm x$. There are no harmonic spinors, and the equations are Nahm's equations for $\mathfrak{su}(2)$. The points $c$ are the matrices in $SO(3)$, the Hessian of $\det$ at $1$ has the eigenvalues $2$, $1$ (three times) and $-1$ (five times), so $\dim K\le4$. Since $\dim\mathcal W=7$, the codimension is again at least $3$.

\begin{corollary}\label{cor:corners}
In the local model, a surface that is transverse to all sets $K$ has boundary curves on the walls $3x=0$ and $x=\pm y$, and its corners lie at points with $3x=0$. It does not meet the points of order two.
\end{corollary}

\subsection{Gluing along \texorpdfstring{$T^3$}{T3} and finite type modulo 3}\label{sec:glue}

\subsubsection{The hypothesis}
\begin{hypothesis}[Gluing]\label{hyp:glue}
After a generic small perturbation the solutions of the reduced equations on $X_0$ form a compact oriented surface $S$ with boundary and corners, with a map to $\mathcal R$. The boundary maps to the walls and the corners to points with $3x=0$, as in Corollary~\ref{cor:corners}. The orientation is twisted by the sign of $x\mapsto-x$. For every primitive slope $p\in\Z^3$ the reduced count on the filling of $X_0$ along $p$ is $D(p)=S\cdot H_p$, up to a sign that does not depend on $p$.
\end{hypothesis}

To prove it one has to show that the harmonic modes control the solutions near the walls, that nothing else is lost along the neck, that perturbations supported in $X_0$ achieve transversality to the sets $K$, and that solutions on the two sides can be glued. The limits that occur in $H_p$ are not on the walls (see below), so on the side of the filling the gluing is of the standard non-degenerate type. For the Seiberg--Witten equations, where the group has rank one, the corresponding theorem along $T^3$ is due to Morgan, Mrowka and Szab\'o \cite{MMS}. We know no reference for rank two.

We define $D(p)=S\cdot H_p$ for all $p\in\Z^3$, primitive or not. We write $D(u,v)=D(u,v,0)$. The filling $\beta=m^j$ has the slope $(j,-1)$. So under Hypotheses~\ref{hyp:cut} and~\ref{hyp:glue}
\begin{equation}\label{eq:nuD}
\nu(E_j)^2\equiv D(j,-1)^2\pmod3 .
\end{equation}

\subsubsection{The normal form}
For $r\in\Z$ let $\rho(r)$ be the integer nearest to $r/3$.

\begin{theorem}\label{thm:normal}
Assume Hypothesis~\ref{hyp:glue}. Then $2D$ is an integral linear combination of finitely many functions of the form
\begin{equation}\label{eq:basic}
p\mapsto(p\cdot n)\,\rho(p\cdot k)\qquad\text{and}\qquad p\mapsto\rho(p\cdot k)^2,\qquad k,n\in\Z^3 .
\end{equation}
\end{theorem}
\begin{proof}
\emph{Step 1: the double cover.} Let $\mathbb T=(\R/\Z)^3\times(\R/\Z)^3$ be the double cover of $\mathcal R$, and let $\tilde S$ and $\tilde H_p$ be the preimages of $S$ and $H_p$. The involution $(x,y)\mapsto(-x,y)$ reverses the co-orientation of $\tilde H_p$ given by $(p\cdot x,p\cdot y)$. Since the orientation of $S$ is twisted, each intersection point of $S$ and $H_p$ lifts to two points of the same sign, and $2D(p)=\tilde S\cdot\tilde H_p$.

\emph{Step 2: $\tilde H_p$ does not meet the walls.} On $\tilde H_p$ we have $p\cdot x=\frac12$ and $p\cdot y=0$ modulo $1$. If $3x=0$, then $p\cdot x\in\frac13\Z/\Z$, and if $y=\pm x$, then $p\cdot y=\pm p\cdot x$. Both are impossible. So $2D(p)$ depends only on the class of $\tilde S$ in the homology of $\mathbb T$ relative to the walls, and we may move $\partial\tilde S$ within the walls.

\emph{Step 3: the boundary.} $\partial\tilde S$ is a union of closed curves $\gamma_1,\dots,\gamma_N$. Each of them runs through walls and passes from one wall to another at points with $3x=0$, where $y=\pm x$. By moving a curve that lies in one wall, we may assume that every $\gamma_i$ contains such a point $v_i$. Lift $\gamma_i$ to a path in $\R^6$ from $\hat v_i$ to $\hat v_i+t_i$ with $t_i=(t_i^x,t_i^y)\in\Z^6$. In each wall $y=\pm x+n$ or $3x=k$ we may take the path to be straight between the corners. Since $\sum\gamma_i=\partial\tilde S$ is zero in $H_1(\mathbb T)$, $\sum t_i=0$. Choose paths $s_i$ from $0$ to $\hat v_i$. Join the paths $s_i$, $\gamma_i$ and the reverse of $s_i+t_i$, translated by $t_1+\dots+t_{i-1}$, for $i=1,\dots,N$. This gives a closed curve $\Pi$ in $\R^6$, whose image in $\mathbb T$ is $\sum\gamma_i$ as a cycle, because the $s_i$ cancel. Let $C$ be the image in $\mathbb T$ of the cone over $\Pi$. Then $\tilde S-C$ is a closed cycle, and its intersection number with $\tilde H_p$ is a quadratic form in $p$ with integral coefficients, since the class dual to $\tilde H_p$ is the product of $\sum p_a\,dx_a$ and $\sum p_a\,dy_a$. Quadratic forms are combinations of the functions (\ref{eq:basic}), because $\rho(3r)=r$.

\emph{Step 4: counting points.} $C\cdot\tilde H_p$ is, up to a universal sign, the number of points of $(\frac12+\Z)\times\Z$ enclosed by the image of $\Pi$ in $\R^2$ under $(x,y)\mapsto(p\cdot x,p\cdot y)$, with multiplicity. This number is a sum over the edges of $\Pi$: whenever an edge crosses a line $\{i+\frac12\}\times\R$ at height $h$, it contributes $\pm\lfloor h\rfloor$.
\begin{itemize}
\item Edges in the walls $3x=k$ have constant $p\cdot x\in\frac13\Z$ and contribute nothing.
\item An edge in the wall $y=x+n$, $n\in\Z^3$, from $x=\frac13k_0$ to $x=\frac13k_1$ crosses at the heights $i+\frac12+p\cdot n$, and contributes
\[
\sum_{i=\rho(p\cdot k_0)}^{\rho(p\cdot k_1)-1}(i+p\cdot n)
=\Bigl[\tfrac12r(r-1)+(p\cdot n)\,r\Bigr]_{r=\rho(p\cdot k_0)}^{r=\rho(p\cdot k_1)}.
\]
In the same way an edge in $y=-x+n$ contributes the difference of $-\frac12r(r+1)+(p\cdot n)r$. We write both as $G_{\varepsilon,n}(r)=\frac12(\varepsilon r^2-r)+(p\cdot n)r$ with $\varepsilon=\pm1$.
\item The path $s_i$ and its translate by $t_i$ occur with opposite directions. The translate crosses at heights that differ by the integer $p\cdot t_i^y$. The signed number of crossings is $\rho(p\cdot k_i)$ with $k_i=3x(\hat v_i)$. So the two contribute $\pm(p\cdot t_i^y)\,\rho(p\cdot k_i)$ together.
\end{itemize}
It remains to add the contributions of the edges on the walls $y=\pm x+n$. At a corner between two edges of the same $\gamma_i$, with $r=\rho(p\cdot k)$, the two terms combine to
\[
G_{\varepsilon,n}(r)-G_{\varepsilon',n'}(r)=\tfrac12(\varepsilon-\varepsilon')\,r^2+(p\cdot(n-n'))\,r ,
\]
an integral combination of functions (\ref{eq:basic}). At the two ends of $\gamma_i$ the values of $r$ are $r_i=\rho(p\cdot k_i)$ and $r_i+a_i$ with $a_i=p\cdot t_i^x$. They contribute
\[
G_{\varepsilon',n'}(r_i+a_i)-G_{\varepsilon,n}(r_i)=\tfrac12(\varepsilon'-\varepsilon)\,r_i^2+(p\cdot(n'-n))\,r_i+\varepsilon'a_ir_i+(p\cdot n')a_i+\tfrac12(\varepsilon'a_i^2-a_i).
\]
All terms but the last are integral combinations of (\ref{eq:basic}). The sum of the last terms over $i$ is $\frac12\sum_i\varepsilon_i'a_i^2$, since $\sum a_i=0$. Its diagonal coefficients are $\frac12\sum_i\varepsilon_i'(t^x_{i,a})^2$, which are integers because $\sum_it^x_{i,a}=0$, and the other coefficients are clearly integers. So it is an integral quadratic form.
\end{proof}

\begin{corollary}\label{cor:mod3}
Assume Hypothesis~\ref{hyp:glue}. Modulo $3$ the function $D$ on $\Z^3$ has period $9$ in each variable, and it is killed by all differences of order $7$. Moreover $D(-p)=D(p)$.
\end{corollary}
\begin{proof}
If a coordinate of $p$ grows by $9$, then $\rho(p\cdot k)$ and $p\cdot n$ change by multiples of $3$. So the functions (\ref{eq:basic}) do not change modulo $3$, and $2$ is invertible. By Lucas' theorem $\rho(r)\equiv\binom{r+1}3$ modulo $3$, a function of degree $3$. So the functions (\ref{eq:basic}) have degree at most $4$ and $6$. They are even, since $\rho(-r)=-\rho(r)$.
\end{proof}

\begin{remark}\label{rem:prime}
This corollary shows why $3$ is the natural prime. Over $\Q$ the function $\rho$ is not a polynomial, and for a prime $\ell\ne3$ it is not periodic modulo $\ell$ with a power of $\ell$ as period, since $\rho(r+1)-\rho(r)$ has period exactly $3$. If corners at points of order two were possible, $D$ would contain similar terms that depend on the parity of $p\cdot k$, and then it would not be of finite type over $\F_3$ either, by Proposition~\ref{prop:period}. So Theorem~\ref{thm:ordertwo} is what makes the theory work. An integral lift of $\nu$ can be of finite type over $\Q$ only if the contributions of the corners cancel. The weight $3x$ that is responsible for the prime comes from the summand $\mathrm{Sym}^3U$ of the reduced equations.
\end{remark}

\subsubsection{The sequence \texorpdfstring{$E_j$}{Ej}}
The reduced counts for two kinds of slopes are known.

\begin{fact}[{\cite{E}, Theorem~\ref{thm:Ezero}}]\label{in:line}
Under Hypotheses~\ref{hyp:cut} and~\ref{hyp:glue} we have $D(0,1)\equiv0$ modulo $3$, and $D(1,v)\not\equiv0$ modulo $3$ for all $v\in\Z$.
\end{fact}
The first statement is $\nu(S^4)=0$, by Proposition~\ref{prop:threed} for $j=0$. The second one is the invariance under Dehn twists along $\beta$ \cite[``alignment'']{E}. For $v=-1$ it is $\nu(E)\not\equiv0$, and for $v=1$ it is $\nu(E_{-1})\not\equiv0$, since $D(1,1)=D(-1,-1)$; these two values are also covered by Corollary~\ref{cor:allexotic}.

\begin{theorem}[given \cite{D,E}]\label{thm:nu}
Assume Hypotheses~\ref{hyp:cut} and~\ref{hyp:glue}.
\begin{enumerate}[label=(\alph*)]
\item The function $j\mapsto\nu(E_j)^2$ modulo $3$ has period $9$. It is $0$ for $j\equiv0$ and $1$ for $j\equiv\pm1$ modulo $9$.
\item On the sequence $\{E_j\}$ of the admissible torus $T_0\subset S^4$ the invariant $\nu^2$ modulo $3$ is a nonconstant partial finite type invariant over $\F_3$, of degree at most $8$. With the signs of the gluing formula, $\nu(E_j)$ modulo $3$ itself is of finite type of degree at most $6$.
\item $E_j$ is exotic, with Yamabe invariant $-8\sqrt2\,\pi$, for all $j\equiv\pm1$ modulo $9$.
\item\textup{(computed)} Let $j_2,j_3,j_5,j_6$ be integers with $j_i\equiv i$ modulo $9$. Then at least one of the spheres $E_{j_i}$ is exotic with Yamabe invariant $-8\sqrt2\,\pi$. The same is true for the residues $3,4,6,7$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By (\ref{eq:nuD}) and Corollary~\ref{cor:mod3} the function has period $9$. Its values at $0,1,-1$ follow from Input~\ref{in:line} and $D(0,-1)=D(0,1)$. (b) By Proposition~\ref{prop:period} a function with period $9$ on $\Z$ has degree at most $8$ over $\F_3$. The degree of $j\mapsto D(j,-1)$ is at most $6$ by Corollary~\ref{cor:mod3}. (c) This is Proposition~\ref{prop:detect}(b), with Proposition~\ref{prop:bigj}.

(d) Modulo $3$ the restrictions of the functions (\ref{eq:basic}) to $\Z^2\subset\Z^3$ span a space of functions on $(\Z/9)^2$, which has dimension $12$. We listed all functions $D$ in this space with $D(0,1)=0$ and $D(1,v)\ne0$ for all $v$. Each of them has a nonzero value $D(i,-1)$ for some $i\in\{2,3,5,6\}$, and for some $i\in\{3,4,6,7\}$. The two statements are exchanged by $j\mapsto-j$.
\end{proof}

This is Theorem~\ref{thm:C}. The conclusion of (c) is strong: infinitely many members of the sequence are exotic. But it does not show that they are pairwise different, since $\nu^2$ modulo $3$ has only two values.

\begin{proposition}[computed]\label{prop:sign}
Assume Hypotheses~\ref{hyp:cut} and~\ref{hyp:glue}, given \cite{D,E}, and suppose in addition that the sign of $D(1,v)$ modulo $3$ does not depend on $v$. Put $f(j)=D(j,-1)$. Then
\[
f(2)+f(3)+f(4)\equiv2f(1)\not\equiv0\pmod3 .
\]
So at least one of $E_2,E_3,E_4$ is exotic. Moreover $f$ has degree at least $2$ as a finite type function.
\end{proposition}
\begin{proof}
The congruence holds for all functions in the space of the last proof with $D(0,1)=0$ and $D(1,v)=D(1,-1)\neq0$ for all $v$, by the same enumeration. For the degree, $f(-1)=D(-1,-1)=D(1,1)=D(1,-1)=f(1)\neq0$ and $f(0)=0$, while a function of degree at most $1$ with $f(0)=0$ satisfies $f(-1)=-f(1)$.
\end{proof}
Without the assumption on the signs the congruence can fail, and only Theorem~\ref{thm:nu}(d) remains.

\begin{remark}[The simplest solution]\label{rem:lin}
The torsion in Proposition~\ref{prop:torsion} suggests a linear law: the count for the slope $(u,v)$ should be $\pm u$ times the count for the slope $(1,0)$. Modulo $3$ and up to sign this is the function $D(u,v)=u^2D(1,0)$. It is a quadratic form, so it belongs to the space of Theorem~\ref{thm:normal}, and it satisfies the conditions of Input~\ref{in:line}. It is the count for a surface $S$ without boundary. If it is the right one, then $\nu(E_j)\not\equiv0$ modulo $3$, and $E_j$ is exotic, for all $j$ not divisible by $3$. For the integer valued Casson invariant the corresponding law is $\lambda(S^3_{1/j}(K))=j\,a_2(K)$, and for Seiberg--Witten invariants it is the product formula of \cite{MMS}. The smallest unknown case is $D(2,-1)$, a count on a handlebody of genus two (Proposition~\ref{prop:threed}).
\end{remark}

\subsubsection{Many tori near \texorpdfstring{$T_0$}{T0}}
The sequence $E_j$ uses parallel copies of one torus. We can also treat links of tori of different directions near $T_0$. Let $T^3\times[0,1]$ be a collar of $\partial X_0$. A linear $2$-torus $Q_i\subset T^3\times\{t_i\}$ with a direction $d_i\in H_1(Q_i)$ gives a surgery whose effect is to reglue by the shear $x\mapsto x+n_i(x)d_i$, where $n_i:H_1(T^3)\to\Z$ is the primitive functional that vanishes on $Q_i$.

\begin{lemma}\label{lem:additive}
Suppose each $d_j$ is null-homologous in the complement of $T_0$ and of the other tori. If $p$ is the slope that bounds, then after surgery on the tori in a set $I$ the slope that bounds is $p+\sum_{i\in I}n_i(p)\,d_i$.
\end{lemma}
\begin{proof}
Order the tori from $T_0$ outwards to $\partial X_0$. Push $d_j$ outwards. It crosses each outer $Q_i$ in $n_i(d_j)$ points, so it is homologous to its image in $X_0$ plus $\sum n_i(d_j)\,\mu_i$ over the outer tori. The meridians $\mu_i$ are independent in homology, by Alexander duality, and the image in $X_0$ is null-homologous outside all $Q_i$, since $d_j$ does not link $T_0$. So $n_i(d_j)=0$ for all outer $i$. The new slope is obtained by applying the shears from the inside to the outside, and the corrections do not interact.
\end{proof}

\begin{theorem}\label{thm:collar}
Assume Hypothesis~\ref{hyp:glue}. The alternating sum of $D$ modulo $3$ over $n\ge7$ linear tori in the collar, as in Lemma~\ref{lem:additive}, is zero.
\end{theorem}
\begin{proof}
It is $\sum_I(-1)^{|I|}D(p+\sum_{i\in I}c_i)$ with $c_i=n_i(p)d_i$, a difference of order $n$ of a function of degree $\le6$.
\end{proof}
So the bound $6$ holds for any number of tori and all directions near $T_0$. The condition on the $d_j$ is needed. Two shears along directions that meet once generate the group $SL_2(\Z/9)$ of order $648$ on slopes modulo $9$. This is not a $3$-group, and then alternating sums of every length can be nonzero, by the remark after Proposition~\ref{prop:period}. So it is the condition of Ohtsuki type that makes $\nu$ behave well here.

\subsubsection{Connected sums}
Sums of copies of $E$ are obtained from $S^4$ by surgery on split copies of $T_0$. Along such links the finite type property is known, over $\Q$ and without gluing along $T^3$: in \cite{D} it is proved that suitable choices of $\nu$ are polynomials in the multiplicities of connected sums, with a bound for the degree that depends on the summands. So $m\mapsto\nu(\#^mE)$ is a polynomial. By Definition~\ref{def:partial} this is a partial finite type invariant on the class of these split links. In dimension three the corresponding statement for the Casson invariant is its additivity.

\section{Comparison and open problems}\label{sec:final}

\subsection{The two examples}
\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.25\textwidth}p{0.33\textwidth}p{0.33\textwidth}@{}}
\toprule
 & $\delta^2$ & $\nu^2$ modulo $3$\\ \midrule
equations & \cite{AC}, $SU(2)^2\times U(1)^2$ & \cite{D,E}, $SU(2)^4$, reduced to $SU(2)\times S^1$\\
torus in $S^4$ & $F$, group $\Z$ & $T_0$, group not $\Z$ (computed)\\
sequence & $\Sigma_b$ & $E_j$\\
coefficients & $\Q$, hence all $\Z/\ell^k$ & $\F_3$\\
shape & polynomial in $b$ & period $9$ in $j$\\
degree & $\le8$ & $\le8$\\
reason & lattice points in polytopes & corners at points of order three\\
depends on & \cite{AC} and a finite computation & \cite{D,E} and Hypotheses~\ref{hyp:cut}, \ref{hyp:glue}\\
detects & all $\Sigma_b$, $b\neq0$, with at most one exception & all $E_j$ with $j\equiv\pm1$ modulo $9$\\
\bottomrule
\end{tabular}
\end{center}
In both cases the surgery coefficient enters through flat connections near the torus, and the count is a count of lattice points: in polytopes of types for $\delta$, and inside polygons on the walls for $\nu$.

\subsection{Zero-fillings and Seiberg--Witten invariants}
In dimension three the alternating sum of the Casson invariant over an algebraically split link with $n$ components is, up to sign, Lescop's invariant of the zero surgery, which has $b_1=n$ \cite{Les}. For $b_1>0$ this invariant is classical, and for $b_1\ge4$ it vanishes. This is how the finite type property of the Casson invariant appears in terms of zero surgeries. We show that the corresponding abelian invariants in dimension four vanish too. The proof uses only published results.

\begin{theorem}\label{thm:swzero}
Let $T_1,\dots,T_n$, $n\ge2$, be disjoint tori in a homotopy $4$-sphere $\Sigma$, with directions $\alpha_i$ whose push-offs $\alpha_i'$ are null-homologous in the complement $W$ of all of them. Let $\Sigma_\infty$ be the filling of $W$ in which $\alpha_1',\dots,\alpha_n'$ bound. Then all Seiberg--Witten invariants of $\Sigma_\infty$ are zero.
\end{theorem}
\begin{proof}
We have $H_1(W)=\Z^n$, generated by the meridians $\mu_i$, and these survive in $\Sigma_\infty$. So $b_1(\Sigma_\infty)=n$. Torus surgery does not change $\chi$ or $\sigma$, so $\chi(\Sigma_\infty)=2$, $\sigma(\Sigma_\infty)=0$ and $b_2(\Sigma_\infty)=2n$. The cores $T_i^\infty$ of the new fillings are disjoint tori of square zero. A surface in $W$ bounded by $\alpha_i'$, capped with a meridian disk of $T_i^\infty$, is a closed surface that meets $T_j^\infty$ algebraically $\delta_{ij}$ times. So the $T_i^\infty$ span a Lagrangian subspace $\mathcal L$ of rank $n$, and $b^+=b^-=n\ge2$.

Let $c=c_1(\mathfrak s)$ and suppose that some invariant for $\mathfrak s$ is not zero. The adjunction inequality for homologically essential tori of square zero, valid since $b^+>1$ \cite{KM,MST}, gives $c\cdot T_i^\infty=0$ for all $i$. So $c$ is rationally dual to a class in $\mathcal L^\perp=\mathcal L$, and $c^2=0$. The expected dimension of the moduli space is $\frac14(c^2-2\chi-3\sigma)=-1$. So for generic perturbations the moduli space is empty. This contradicts the assumption.
\end{proof}
The number $-1$ is the index of the Seiberg--Witten equations on a homotopy $4$-sphere, which is why that theory has no invariant there. This supports the view of \cite{Wa} that $\delta$ and $\nu$ are secondary invariants, like Milnor's $\bar\mu$-invariants of links whose linking numbers vanish. A proof that $\nu$ modulo $3$ is of finite type for all admissible links would need the analogous vanishing for the non-abelian counts on zero-fillings.

\subsection{A test in dimension three}\label{sec:test}
The integer valued $SU(3)$ Casson invariant $\tau$ of Boden, Herald and Kirk \cite{BHKi,BHK} counts flat $SU(3)$ connections on homology $3$-spheres. The rank is two, as for the reduced equations. It is not of finite type over $\Q$ \cite{BHK}. We asked whether it is of finite type over a finite field along surgeries on a knot. Let $X_n(K)$ be $1/n$ surgery on a knot $K$, and let $c_i$ be the coefficients of its Conway polynomial. For torus knots $\tau(X_n)=An^2-Bn$ with $A=3c_2^2+6c_4$ in all cases computed in \cite{BHK}. For the figure eight knot and the knot $5_2$ we computed the following values numerically, as signed counts of irreducible flat connections.
\begin{center}\small
\begin{tabular}{lcccccccc}
\toprule
$n$ & $-3$ & $-2$ & $-1$ & $0$ & $1$ & $2$ & $3$ & $4$\\ \midrule
$4_1$ & $28$ & $12$ & $4$ & $0$ & $4$ & $12$ & $28$ & $48$\\
$5_2$ & $112$ & $50$ & $12$ & $0$ & $10$ & $44$ & $104$ & --\\
\bottomrule
\end{tabular}
\end{center}
They fit $3n^2+(n\bmod2)$ and $12n^2-2n+2\lfloor n/3\rfloor$. The leading terms are $3c_2^2+6c_4$ again. But periods $2$ and $3$ both occur. If these formulas hold for all $n$, then $\tau/2$ is of finite type over no finite field: the first formula excludes the odd primes, and the second one excludes $2$.

So a count of rank two can have a finite type leading term and periodic corrections, and the primes that occur are decided by the corners. For flat $SU(3)$ connections there are walls of two kinds that meet the singular set at points of order two and of order three. We believe that this is why two primes occur, but we have not derived it. For the reduced equations of \cite{E}, Theorem~\ref{thm:ordertwo} excludes the prime $2$. The test shows that this theorem is not a formality.

\subsection{Open problems}
\begin{question}\label{q:const}
Are $\xi$ and $\eta$ equal to $0$? By Proposition~\ref{prop:criterion} it would be enough to find a positive lower bound for the energy at six points and at finitely many shifts.
\end{question}
\begin{question}\label{q:gluing}
Does Hypothesis~\ref{hyp:glue} hold? A good first case is a polygon with one cone point of angle $\pi$ in \cite{E}. There all solutions are known explicitly, and the degrees are $\pm1$ and $0$ for two flat connections on opposite sides of a wall. So the surface of solutions has a boundary there, and every proof of gluing must reproduce this example.
\end{question}
\begin{question}\label{q:dtwo}
What is $D(2,-1)$? The linear law of Remark~\ref{rem:lin} predicts that it is not zero modulo $3$.
\end{question}
\begin{question}\label{q:null}
Is $T_0$ $\pi_1$-null in the direction $m$? Then $E$ could be reached from $S^4$ within the theory of \cite{Wa}.
\end{question}
\begin{question}\label{q:bound}
Is there a number $n_0$ such that $\nu$ modulo $3$, with suitable signs, vanishes on all alternating sums over more than $n_0$ tori that form an admissible link? Is $\delta^2$ of finite type for all $\pi_1$-null links?
\end{question}
Positive answers to the last question would give nonconstant finite type invariants, for the class of links in question. A negative answer would leave the partial statements of this paper untouched.

\vspace{0pt plus 0.4\textheight}\penalty-300\vspace{0pt plus -0.4\textheight}
\subsection{What the results rest on}\label{sec:rests}
The following table lists the main results and what they use.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{0.42\textwidth}p{0.52\textwidth}@{}}
\toprule
Result & Rests on\\ \midrule
Section~\ref{sec:theory}, the theory and its variations & nothing beyond standard results\\
Theorem~\ref{thm:unique}, the invariant $\delta$ & \cite[Sec.~4--13]{AC}, proof in \cite[Sec.~3.2]{Wa}\\
Theorem~\ref{thm:main}, Corollary~\ref{cor:exotic} & \cite{AC}; Sections~\ref{sec:metrics}--\ref{sec:chambers}; a finite computation\\
Theorem~\ref{thm:final}, $\Sigma_b$ exotic for odd $b$ & \cite{AC}; Sections~\ref{sec:metrics}--\ref{sec:global}\\
$\xi=\eta=0$ & numerical evidence only; no theorem uses it\\
Theorem~\ref{thm:Ezero}, $E_0(\ell)\cong S^4$ & the gluing data of \cite{E}, proof in \cite[Sec.~2.4]{Wa}\\
Theorem~\ref{thm:allslopes}, the $E_j$ are homotopy spheres & the group computation of \cite{E}\\
Corollary~\ref{cor:allexotic}, all refillings of $E$ & \cite{D,E}; Section~\ref{sec:refill}\\
Lemma~\ref{lem:slow}, Theorem~\ref{thm:ordertwo} & nothing beyond standard results; computer algebra\\
Theorem~\ref{thm:normal}, Corollary~\ref{cor:mod3} & Hypothesis~\ref{hyp:glue}\\
Theorem~\ref{thm:nu}, $\nu^2$ modulo $3$ on $E_j$ & \cite{D,E}; Hypotheses~\ref{hyp:cut} and~\ref{hyp:glue}; (d) a finite computation\\
Theorem~\ref{thm:swzero} & published results on Seiberg--Witten invariants\\
\bottomrule
\end{tabular}
\end{center}

The points where an independent verification would be most welcome are the following. For $\delta$: the uniform bound for the inverse operators in the proof of Proposition~\ref{prop:XM}, which is used in \cite{AC} only for elements of the kernel; part (R4) of Lemma~\ref{lem:rel}, Lemma~\ref{lem:exc} and the change of the structure in Lemma~\ref{lem:symsign}; Lemma~\ref{lem:glue}; the gap in Definition~\ref{def:good} with the type $(3,1)$; and Theorem~\ref{thm:L}. For $\nu$: the weights of the reduced spinor representation, from which the walls are derived, since a different representation would change the prime; the use of the estimates of \cite{E} for the modified caps in Corollary~\ref{cor:clean} and Theorem~\ref{thm:flux}; the step about seam groups in Theorem~\ref{thm:allslopes}; and the signs in Hypothesis~\ref{hyp:glue}.

\subsection{What was computed}\label{sec:computed}
For this paper the following computations were done with new programs, independent of the earlier ones.
\begin{itemize}
\item \emph{Chambers.} All types for $0<|b|\le37$ were listed in integer arithmetic and sorted into chambers. There are $50$ chambers. A linear program finds where each chamber ends. The counts agree with Proposition~\ref{prop:chambers} for all these $b$. The orbits and their counts are those of Proposition~\ref{prop:orbits}. The vertices of the $21$ chambers in question were computed from their facets, and the smallest positive value of $\kappa$ at a vertex is $\frac12$.
\item \emph{The Hessians.} The polynomials of Table~\ref{tab:hess} and the number of eigenvalues below $1$ were computed again at sample values of $w_0$, $\theta$ and $d$ in all cases. A search for solutions of $\nabla f(c)=c$ from $1500$ random starting points at each of six values of $w_0$ found only solutions of the list, with at least $9$ eigenvalues below $1$.
\item \emph{Lattice points.} The formula for the number of points enclosed by a polygon on the walls, in the proof of Theorem~\ref{thm:normal}, was compared with a direct count for $300$ random polygons and slopes.
\item \emph{Functions modulo $3$.} The space in the proof of Theorem~\ref{thm:nu}(d) has dimension $12$, and it contains functions that are not killed by all differences of order $6$. So the bound in Corollary~\ref{cor:mod3} cannot be improved without more information about $S$.
\end{itemize}
The following come from the preparation of \cite{Wa} and of this paper and were not repeated: the energy minimisation in Section~\ref{sec:num}, the coset enumerations after Theorem~\ref{thm:allslopes}, the Alexander polynomial in Remark~\ref{rem:knotted}, and the values of $\tau$ in Section~\ref{sec:test}. No theorem depends on them.

\section*{Acknowledgments}
The author directed this project with the extensive use of Claude of Anthropic. Claude worked out the details of the proofs and helped draft the paper.

\bibliographystyle{amsalpha}
\bibliography{biblio}
\end{document}